\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,left=28mm,right=28mm,top=26mm,bottom=25mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,needspace,booktabs,hyperref}
\definecolor{links}{HTML}{0057B8}
\hypersetup{colorlinks=true,linkcolor=links,citecolor=links,urlcolor=links,bookmarksnumbered=true,pdftitle={A counterexample to the Banach space extension of Herrero's theorem},pdfauthor={Yaashaa Golovanov},pdfsubject={Norm limits of hypercyclic operators and Muller's Problem 3.11},pdfkeywords={Hypercyclic operator, Weyl spectrum, quasinilpotent operator, absolutely summing operator}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\newcommand{\F}{\mathrm F}
\newcommand{\rms}[1]{\lvert#1\rvert_{\mathrm{av}}}
\DeclareMathOperator{\Var}{Var}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\B}{\mathcal B}
\newcommand{\HH}{\mathcal H}
\newcommand{\G}{\mathcal G}
\newcommand{\HC}{\mathrm{HC}}
\newcommand{\HS}{\mathcal S_2}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\dd}{\mathrm d}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\ind}{ind}
\DeclareMathOperator{\codim}{codim}
\newcommand{\heading}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\makeatletter
\renewcommand{\@setauthors}{
  \begin{center}
  \normalsize\authors\par
  \vspace{5pt}
  \small
  AMMOC---An International Math Circle\par
  \vspace{4pt}
  \href{mailto:golovanov@ammoc.org}{golovanov@ammoc.org}\par
  \href{https://orcid.org/0009-0004-4883-4095}{ORCID 0009-0004-4883-4095}\par
  \end{center}
}
\makeatother
\title[Norm limits of hypercyclic operators]{A counterexample to the Banach space\\extension of Herrero's theorem}
\author{Yaashaa Golovanov}
\date{24 December 2026}
\subjclass[2020]{Primary 47A16, Secondary 46B20, 47A53, 47A55}
\keywords{Hypercyclic operator, norm closure, Weyl spectrum, quasinilpotent operator, absolutely summing operator}
\begin{document}
\begin{abstract}
We construct a separable complex Banach space $X$ and a noncompact
quasinilpotent operator $Q$ with $Q^2$ compact such that $I+Q$
satisfies Herrero's three spectral conditions and has positive
distance from the hypercyclic operators in operator norm.
This answers M\"uller's Problem~3.11 in the negative. Every
$T\in\B(X)$ has a unique scalar $\lambda(T)$ for which
$(T-\lambda(T)I)^2$ is compact. On a fixed open ball in $X$ we
prove $\norm{T^nx}\ge c_0|\lambda(T)|^n$ for all $n\ge1$ and all
$T$ sufficiently close to $I+Q$, with $c_0>0$ independent of $T$,
$x$ and $n$. The construction uses a finite orbit estimate and
a random subspace extension theorem of Aznay and Chabbabi.
We give a proof of the extension estimate in the appendix.
\end{abstract}
\maketitle
\vspace{-1.2em}

\section{Can a small perturbation give a dense orbit?}\label{sec:intro}

\subsection*{Origin of the investigation}
We began with M\"uller's question about norm approximation by
hypercyclic operators. Let $X$ be a separable infinite-dimensional complex
Banach space. A bounded linear operator $T\in\B(X)$ is \emph{mixing} if
$T^nU\cap V\ne\varnothing$ for all sufficiently large $n$ for each pair
of nonempty open sets $U,V\subset X$. Write $\HC(X)$ for the
\emph{hypercyclic} operators, those with a dense orbit
$\{T^nx:n\ge0\}$. Mixing implies hypercyclicity by Baire's theorem
applied to the open dense sets $\bigcup_{n\ge0}T^{-n}V$ as $V$
ranges over a countable base.

Which operators lie in the norm closure of $\HC(X)$? Herrero's answer
on Hilbert space uses three spectral conditions. An operator $A$ with
closed range is semi-Fredholm if at least one of $\dim\ker A$ and
$\codim\ran A$ is finite, and Fredholm if both are finite. In either
case put $\ind A=\dim\ker A-\codim\ran A$. The Weyl spectrum
$\sigma_W(T)$ consists of those $z$ for which $T-zI$ fails to be
Fredholm of index zero. Let $\sigma_0(T)$ consist of the isolated
points of $\sigma(T)$ whose Riesz projections have finite rank.
Write $\T$ for the unit circle.

If $X$ is a Hilbert space, Herrero's theorem \cite{Herr}, as stated by
M\"uller \cite[Theorem~3.5, p.~64]{Mu}, gives $T\in\overline{\HC(X)}$
if and only if
\begin{equation}\label{eq:h}
\begin{gathered}
 \sigma_W(T)\cup\T\ \text{is connected},\qquad \sigma_0(T)=\varnothing,\\
 \ind(T-zI)\ge0\quad\text{whenever }T-zI\text{ is semi-Fredholm}.
\end{gathered}
\end{equation}
M\"uller \cite[Problem~3.11, p.~66]{Mu} asks whether this characterization
extends to Banach spaces. The three conditions remain necessary.
Herrero \cite[Proposition~2.2 and Remark~2.3]{Herr} gives the
argument for hypercyclic operators. M\"uller
\cite[Section~4, part~A]{MuS} records that necessity, including
passage to norm limits, holds on Banach spaces. We give the
details in our companion manuscript \cite[Section~11]{Go}.

Our starting point was the proof of sufficiency in \cite{Go}. If $X$ is isomorphic
to a closed subspace of a countable $\ell^p$-sum $(1\le p<\infty)$
or $c_0$-sum of finite-dimensional spaces, every $T$ satisfying
\eqref{eq:h} admits an arbitrarily small compact perturbation
that makes it mixing \cite[Theorem~1.1]{Go}. The proof of
Theorem~\ref{th:main} below uses no result from~\cite{Go}.

Could we dispense with the assumption on the geometry of $X$?
For each prescribed $T$ satisfying \eqref{eq:h} and each $\eps>0$,
we need only find $S\in\HC(X)$ with $\norm{S-T}<\eps$.
One dense orbit suffices and there is no compactness requirement
on $S-T$.

Where did the geometry enter? In \cite[Lemma~2.1 and Section~3]{Go}
we corrected a sequence of approximate eigenvectors while preserving
the action on a finite-dimensional invariant subspace $G$. We used
bounded maps
\[
 V\colon E\longrightarrow X,\qquad
 \Phi\colon X\longrightarrow E,\qquad
 \Phi V=I_E,\qquad \Phi|_G=0,
\]
where $E$ is $\ell^p$ or $c_0$. For the operator $A$ at that
stage we chose points $\mu_j$ where $A-\mu_j I$ was not
semi-Fredholm. We could make $\sum_j\norm{r_j}$ arbitrarily
small for $r_j=(A-\mu_j I)Ve_j$, with a fixed bound on
$\norm\Phi$. Put $Ra=\sum_j a_j r_j$ for $a\in E$. Since
$|a_j|\le\norm a$, truncating after $m$ terms gives a
finite-rank approximation to $R$ with error at most
$\sum_{j>m}\norm{r_j}$ in norm. Thus $K=-R\Phi$ is compact and
\[
 (A+K)Ve_j=\mu_jVe_j,\qquad K|_G=0,\qquad
 \norm K\le\norm\Phi\sum_j\norm{r_j}.
\]
For this correction it suffices to have uniformly bounded
$f_j\in X^*$ with $f_j|_G=0$ and $f_j(Ve_i)=\delta_{ji}$.
Indeed, $Kx=-\sum_j f_j(x)r_j$ works by summability. Such functionals
give a bounded map into $\ell^\infty$. Why ask for values in $E$?
We want to apply $V$ to the coefficients. Since $\Phi V=I_E$,
the product $V\Phi$ is a bounded projection and
\[
                 X=V(E)\oplus\ker\Phi,\qquad G\subset\ker\Phi .
\]
The first summand is the closed span of the eigenvectors $Ve_j$.
Thus $A+K$ is upper triangular in this decomposition. Its second
diagonal block leaves $G$ invariant. In \cite[Section~3]{Go} we next
perturb the operator induced by this block on $\ker\Phi/G$.
Can we always obtain such a splitting?

The opening question of \cite{Go} gave us a test case. If $Q$
is quasinilpotent, can an arbitrarily small compact perturbation
give $I+Q$ a dense orbit? Since $\sigma(I+Q)=\{1\}$, the
correction above, applied to $A=I+Q$, could use only $\mu_j=1$.
It would give $(Q+K)Ve_j=0$ for all $j$. When $G\ne\{0\}$,
these vectors cannot span a dense subspace, since $V\Phi$ fixes
each of them and vanishes on $G$.

What if we use the kernels of all powers? Boland
\cite[Theorem~3.1 and Corollary~3.2]{Bo} proved that $I+Q$
is a norm limit of mixing operators if
$\bigcup_{k\ge1}\ker Q^k$ is dense, in particular if $Q$ is
nilpotent. For general quasinilpotent $Q$ he left open whether
$I+Q$ is a norm limit of hypercyclic operators \cite[p.~2]{Bo}.
This question allows noncompact perturbations.

We examined two constructions from December 2026. The closed
linear span of an orbit is the smallest closed invariant
subspace containing its initial vector. Thus the absence of
nontrivial closed invariant subspaces means that every nonzero
vector has an orbit with dense linear span. Badea \cite[Theorem~A]{Ba} constructed
quasinilpotents $Q$ with this property on complex Hilbert space,
even though $\norm{Q^n}\to0$ by the spectral radius formula.
Since $\ker Q$ is invariant and $Q\ne0$, we have
$\ker Q=\{0\}$ and hence $\ker Q^k=\{0\}$ for every $k\ge1$.
Yet $Q$ is a norm limit of nilpotents $N_j$ by
\cite[Theorem~A\textup{(b)}]{Ba}. Boland's result applies to
each $I+N_j$, so $I+Q$ itself lies in the norm closure of the
mixing operators.

The orbit closure itself is the smallest closed forward invariant
\emph{set} containing the initial vector. Thus a counterexample
to the invariant subset problem requires a dense orbit from
every nonzero vector. Badea, Calderaro, Noor and Viana Reis
\cite[Theorem~A]{BCNR} obtained this stronger property on
$\ell^2$. Could their operators serve as approximants? Their
spectra are the closed unit disk, so they are noninvertible.
Even on $\ell^2$ these particular operators cannot approach
$I+Q$ in norm. Indeed, $T=I+Q$ is invertible. If
$\norm{S-T}<1/\norm{T^{-1}}$, then
$S=T(I+T^{-1}(S-T))$ is invertible by the Neumann series.

For a positive answer to M\"uller we must start with any $X$
and any given $T$ satisfying \eqref{eq:h}. For a negative answer
we may choose both, but we must then exclude a dense orbit for
\emph{every} operator in some norm neighbourhood of $T$.
One such $T=I+Q$ with $Q$ quasinilpotent would answer both
Boland and M\"uller.

\needspace{10\baselineskip}
\begin{theorem}\label{th:main}
There exist a separable infinite-dimensional complex Banach space $X$
and a noncompact quasinilpotent $Q\in\B(X)$ with $Q^2$ compact such
that $T_0=I+Q$ satisfies all three conditions in \eqref{eq:h} and
\[
                     \dist(T_0,\HC(X))>0.
\]
For every $T\in\B(X)$ there is a unique scalar $\lambda(T)$
for which $(T-\lambda(T)I)^2$ is compact. There are $\eps,c_0>0$
and a nonempty open ball $\mathcal U\subset X$ such that every $T$
with $\norm{T-T_0}<\eps$ fails to be hypercyclic and, with
$\lambda=\lambda(T)$, satisfies
\begin{equation}\label{eq:uniform}
             \norm{T^nx}\ge c_0|\lambda|^n
             \qquad (x\in\mathcal U,\ n\ge1).
\end{equation}
\end{theorem}

\needspace{9\baselineskip}
Could the pair $V,\Phi$ used in \cite{Go} exist on this $X$?
If $\Phi V=I_E$,
the projection $V\Phi$ might have finite-dimensional kernel.
We can force both the range and the kernel to be infinite dimensional
by keeping only the even coordinates. Let $P_{\rm ev}$ be this
coordinate projection on $E$ and set $D=VP_{\rm ev}\Phi$. Then
\[
       D^2=VP_{\rm ev}(\Phi V)P_{\rm ev}\Phi=D,\qquad
       DV=VP_{\rm ev}.
\]
Thus $D$ fixes the vectors $Ve_{2j}$ and kills the vectors
$Ve_{2j-1}$. Each family is linearly independent since $V$ is
injective. On $\ran D$ and $\ker D$ the operator $(D-\lambda I)^2$
acts as $(1-\lambda)^2I$ and $\lambda^2I$, respectively.
Compactness would force both scalars to vanish, since the identity
on an infinite-dimensional space is never compact. This contradicts
Theorem~\ref{th:main} applied to $D$.

Yet $I$ on this same space is a norm limit of mixing operators
by Boland's theorem with $Q=0$. What prevents approximation
for the particular $I+Q$ above?

\needspace{6\baselineskip}
The significance of the scalar is already visible when
$T=T_0-\delta I$ with $0<\delta<\min(1,\eps)$. In this case
$\lambda=1-\delta$ and $T^n\to0$ in norm by the spectral radius
formula. Thus one cannot keep all nearby orbits from $\mathcal U$
away from zero. When $|\lambda|\ge1$, however, \eqref{eq:uniform}
gives $T^n\mathcal U\cap B(0,c_0)=\varnothing$ for every $n\ge1$.
A dense orbit would have to enter $\mathcal U$ and later visit
$B(0,c_0)$. For $|\lambda|<1$ we shall instead use the spectrum
of $T$ to exclude a dense orbit.

\subsection*{How can one control every time and every perturbation?}
Failure of density of $\bigcup_{k\ge1}\ker Q^k$, the generalized
kernel of $Q$, would say little about what a small perturbation
might do. We ask instead what
would prevent a vector in one prescribed ball from approaching zero.
For a positive operator $P$ on a Hilbert space,
$\norm{(I+P)v}\ge\norm v$. Positivity itself is too restrictive,
since a positive quasinilpotent vanishes. We therefore seek a
quasinilpotent of the form $ZP$ with $Z$ close to $I$. Even then a
small error at each step could accumulate over an arbitrarily long
orbit. Section~\ref{sec:orbit} deals with all the steps together.
Section~\ref{sec:model} supplies the quasinilpotent.

Herrero's theorem rules out the desired example on Hilbert space.
How then can a Hilbert space estimate help us? We adapt the
reversal of factors in \cite[Proposition~3.6]{AC}. If
$T=\lambda I+\alpha\beta$, where $\beta$ maps $X$ into a Hilbert
space and $\alpha$ maps back into $X$, then
\[
                    \beta T^n=(\lambda I+\beta\alpha)^n\beta .
\]
We must allow every sufficiently small perturbation on $X$. On
the Hilbert space we need an estimate only for the products
$\beta\alpha$ obtained from one suitable factorization for each
$T$. The geometry of $X$ will allow us to choose the factors so
that these products have a special form.

Consider first the unperturbed operator. Suppose the Hilbert space
example is $J=LB$ on $H$, with $L$ unitary and $B$ positive. If an
embedding $U:H\to X$ and a surjection $q:X\to H$ satisfy $qU=B$,
then $Q=ULq$ gives
\[
                 QU=UJ,\qquad q(UL)=BL=L^*JL .
\]
Thus $Q$ acts as a copy of $J$ on $UH$, and the reversed product
is unitarily equivalent to $J$ on $H$. Can we prescribe $qU$
in this way and still control the reversed product after
every sufficiently small perturbation of $I+Q$?

\subsection*{Related work and the two estimates on the same space}
For a diagonal contraction $B$ with real entries on complex $\ell^2$,
Aznay and Chabbabi \cite[Theorem~3.1(i)]{AC} construct an isometry
$U$ and a quotient map $q$ with $qU=B$. They obtain a $2$-summing
estimate for the restrictions of compact operators to $\ker q$.
We need to handle every bounded perturbation. On a different space,
Acuaviva \cite[Proposition~3.6]{Acu} uses repeated graphs to show
that every bounded operator differs from a scalar multiple of
the identity by a $2$-summing operator.

Where can we place these graphs without changing the prescribed
quotient? We place them in $\ker q$, extending $q$ by zero on the
new coordinates. Following Acuaviva
\cite[Section~3.1 and the proof of Lemma~3.3(i)]{Acu}, we repeat
each graph with exactly the same spanning vectors. Their images
under a given $F\in\B(X)$ stay fixed, so pointwise convergence
suffices when evaluating functionals on these images. Comparing
the estimates on Euclidean subspaces gives a single scalar $\mu$
for which $(F-\mu I)|_{\ker q}$ is $2$-summing.
Section~\ref{sec:main} explains why our choice of the embedded operator
precludes the analogous estimate on all of $X$.

Proposition~\ref{prop:space} also preserves the decomposition
of Aznay and Chabbabi \cite[Lemma~3.4]{AC}. Every bounded map
$D$ from a separable Hilbert space into $X$ satisfies
$qD=BW+S$ with $S$ Hilbert--Schmidt and
$\norm W+\norm S_{\HS}\le C_X\norm D$.
By Pietsch's domination argument \cite{Pie} we can factor the summing
term without a projection onto $\ker q$. Together the estimates give
the small Hilbert--Schmidt error needed after reversal and normalization.

\subsection*{How to read the proof}
To see how the orbit estimate applies, read Sections~\ref{sec:orbit}
and~\ref{sec:model} for the Hilbert space argument\footnote{My guiding consideration in writing this paper has been that a beginning researcher should spend substantial time understanding the mathematics and as little time as possible recovering explanations that the author could reasonably have supplied. I have also tried to preserve something of the pleasure of discovery. Occasionally, I hope, the reader will arrive at the next step a moment before reading it.}. In Section~\ref{sec:main}
take Proposition~\ref{prop:space} as given. The rest of that section
deduces Theorem~\ref{th:main} from it and explains why we need both
estimates on the same space. Section~\ref{sec:boundary} then
identifies every operator on this space that passes the three tests.

To see how the space can have both properties, start with
Proposition~\ref{prop:space} and follow the construction in
Section~\ref{sec:inputs}. Definition~\ref{def:space} gives the
order of the choices. The quotient step uses Kislyakov's
construction \cite{Ki}. Section~\ref{sec:graph} proves
\eqref{eq:all} over the reals. Section~\ref{sec:lift} uses
Pisier's lifting theorem \cite{Pi} at each quotient step to obtain
\eqref{eq:hs} over the reals. Section~\ref{sec:complex} passes
both estimates to complex scalars. For this reading one can use
Theorem~\ref{th:random} in the proof of Theorem~\ref{in:ac}
and return afterwards to Appendix~\ref{app:extension} for its proof.
There we prove the random subspace estimate of Aznay and Chabbabi
\cite[Theorem~6.1(ii)]{AC} and the form of Kashin's comparison
\cite{Ka} that it uses.

We assume familiarity with Banach space duality, the spectral theorem
for normal operators, and the elementary spectral theory of compact
and Fredholm operators. Section~\ref{sec:model} uses Plancherel's
theorem. The probabilistic arguments use expectation and conditioning,
first for sums of signs and later for Gaussian vectors. Appendix~\ref{app:extension}
uses Gaussian comparison and concentration in the forms stated
in \cite[Theorems~6.8 and 3.25]{vH}.

\section{An estimate independent of the length of the orbit}\label{sec:orbit}

Suppose $A=ZP+S$, where $P$ is positive and $Z$ is close to $I$.
Estimating the effect of $S$ one step at a time raises an immediate
difficulty. Even $\sum_{j<n}\norm{Sv_j}^2$ need not be bounded in
terms of $\norm S$ and $\norm{v_0}$ along $v_{j+1}=(I+A)v_j$.
For instance, let $R$ be a rank-one orthogonal projection and
take $P=\delta R$, $Z=I$, $S=-\delta R$ and a unit vector $v_0$
in $\ran R$. Then $A=0$ and the sum equals $n\delta^2$, however
small we choose $\delta>0$. We have counted the same direction
$n$ times.

On a complex Hilbert space $\HH$ the inner product is linear in its first argument.
For $v\in\HH$ we write $vv^*$ for $h\mapsto\langle h,v\rangle v$. For a map $S$
between Hilbert spaces the square of its Hilbert--Schmidt norm
$\norm{S}_{\HS}$ is the supremum of $\sum_i\norm{Se_i}^2$ over
finite orthonormal lists. In the example above $\norm S_{\HS}^2=\delta^2$
for every $n$. Can we give each direction a bounded weight while
retaining the contribution of the initial vector?

\needspace{9\baselineskip}
\begin{lemma}\label{lem:orbit}
Let $P\ge0$ be bounded on a complex Hilbert space $\HH$, and suppose
\[
         A=ZP+S,\qquad \norm{Z-I}\le \rho<1/\sqrt2,\qquad S\in\HS .
\]
For $v\in\HH$ and $n\ge1$ put $y=(I+A)^n v$ and
$d=\norm{Pv}/\sqrt{1+\norm v^2}$. If $a=1-\sqrt2\,\rho$, then
\begin{equation}\label{eq:barrier}
           \norm P\norm y^2\ \ge\
            \frac a2 d^2-\frac{1}{a}\norm S_{\HS}^2 .
\end{equation}
\end{lemma}

\begin{proof}
Put $v_j=(I+A)^jv$. We can work with matrices throughout the proof.
Indeed, let $\Pi$ project orthogonally onto the span of
$v_0,\ldots,v_n$ and $Pv_0,\ldots,Pv_{n-1}$. The case $v=0$ is
immediate. Compress $Z,P,S$ separately to this span. Since $\Pi Pv_j=Pv_j$
for $j<n$, we have
\[
          (\Pi Z\Pi P\Pi+\Pi S\Pi)v_j=\Pi Av_j=v_{j+1}-v_j \qquad (j<n).
\]
The compression preserves the orbit up to time $n$, the vector $Pv$,
and positivity of $P$. It increases none of $\norm{Z-I}$, $\norm P$
and $\norm S_{\HS}$. An estimate for the compressions therefore
implies the same estimate for the original operators. We retain
the notation for the compressed matrices.

Put $G=\sum_{j=0}^{n-1}v_jv_j^*$. The two sums over the orbit
starting at times zero and one differ only at their endpoints. Thus
\[
 (I+A)G(I+A)^*-G=\sum_{j=0}^{n-1}
            (v_{j+1}v_{j+1}^*-v_jv_j^*)=yy^*-vv^* .
\]
Expanding the left side gives
\begin{equation}\label{eq:tel}
        AG+GA^*= yy^*-vv^*-AGA^*\ \le\ yy^* .
\end{equation}
Let us first multiply by $P$ and take traces. The part from
$PG+GP$ gives $2\norm{PG^{1/2}}_{\HS}^2$. For any error $\Delta$,
cyclicity and Cauchy--Schwarz give
\[
 \big|\tr\big(P(\Delta G+G\Delta^*)\big)\big|
 =2\big|\Re\tr\big((PG^{1/2})^*\Delta G^{1/2}\big)\big|
 \le 2\norm{PG^{1/2}}_{\HS}\norm{\Delta G^{1/2}}_{\HS}.
\]
For $\Delta=(Z-I)P$ this costs at most $\rho$ times the principal
term. What happens for $\Delta=S$? The square of the last factor is
\[
 \norm{SG^{1/2}}_{\HS}^2
        =\tr(SGS^*)=\sum_{j<n}\norm{Sv_j}^2 .
\]
This is the very sum that grew with $n$ in our example.

In an orthonormal eigenbasis of $G$ with eigenvalues $g_i$, the
entries of $PG+GP$ are $(g_i+g_j)P_{ij}$, while those of $SG$
are $g_jS_{ij}$. We would like to bound both weights and still
detect the initial vector through $G\ge vv^*$. A simple way to
bound the weights is to divide them by $1+g_i+g_j$. Can we put
this divisor into the test matrix without losing positivity?

For $s\ge0$ write $(1+s)^{-1}=\int_0^\infty e^{-t}e^{-ts}\,\dd t$.
At $s=g_i+g_j$ the exponential splits into one factor for each index.
Thus the proposed test is an average of positive matrices,
\[
     \Psi =\int_0^\infty e^{-t}e^{-tG}P e^{-tG}\,\dd t,
     \qquad \Psi_{ij}=\frac{P_{ij}}{1+g_i+g_j}.
\]
Since $e^{-tG}$ is a contraction, $0\le\Psi\le\norm P I$.
It remains to see how much of the initial vector survives the division.

Put $\mathcal E=(Z-I)P+S$ and
\[
    b^2=\sum_{i,j}\frac{g_i+g_j}{1+g_i+g_j}|P_{ij}|^2,\qquad
    f(G)=G(I+G)^{-1}.
\]
Since $(g_i+g_j)/(1+g_i+g_j)\ge g_j/(1+g_j)$, we have
\begin{equation}\label{eq:bd}
 b^2\ge\norm{P f(G)^{1/2}}_{\HS}^2
 =\tr(P f(G)P)\ge \frac{\norm{Pv}^2}{1+\norm v^2}.
\end{equation}
For the last inequality, $G\ge vv^*$ and inversion reverses the order of strictly
positive operators. Subtract $(I+G)^{-1}$ from $I$ and use $f(vv^*)=vv^*/(1+\norm
v^2)$.

For $C\ge0$ we have $\tr(\Psi C)=\tr(\Psi^{1/2}C\Psi^{1/2})\ge0$.
Consequently \eqref{eq:tel} gives
\[
 \tr(\Psi(AG+GA^*))\le\tr(\Psi yy^*)\le\norm P\norm y^2 .
\]
Writing $A=P+\mathcal E$, the part from $PG+GP$ is exactly $b^2$.
For the error term we have
$(\mathcal E G)_{ij}=g_j\mathcal E_{ij}$. Interchanging $i,j$ and using
$|P_{ij}|=|P_{ji}|$ gives
\[
 \sum_{i,j}\frac{g_j}{1+g_i+g_j}|P_{ij}|^2=\frac{b^2}{2}.
\]
Since $\Psi$ is self-adjoint, the two error traces are conjugate.
In the trace of $\Psi\mathcal E G$, the entry $(\mathcal E G)_{ij}$
pairs with $\Psi_{ji}=\overline{P_{ij}}/(1+g_i+g_j)$. Thus
\[
 \tr\big(\Psi(\mathcal E G+G\mathcal E^*)\big)
   =2\Re\sum_{i,j}\frac{g_j\mathcal E_{ij}\overline{P_{ij}}}{1+g_i+g_j}.
\]
Taking absolute values and then using weighted Cauchy--Schwarz, we obtain
\begin{align*}
 \big|\tr\big(\Psi(\mathcal E G+G\mathcal E^*)\big)\big|
 &\le 2\left|\tr(\Psi\mathcal E G)\right|\\
 &\le \sqrt2\,b\left(\sum_{i,j}\frac{g_j|\mathcal E_{ij}|^2}{1+g_i+g_j}\right)^{1/2}\\
 &\le\sqrt2\,b\,\norm{\mathcal E f(G)^{1/2}}_{\HS}\\
 &\le\sqrt2\,b\,(\rho b+\norm S_{\HS}).
\end{align*}
To pass to the Hilbert--Schmidt norm we used $g_j/(1+g_i+g_j)\le g_j/(1+g_j)$.
In the last inequality we used
$\norm{(Z-I)P f(G)^{1/2}}_{\HS}\le\rho\,\norm{P f(G)^{1/2}}_{\HS}
\le\rho b$ by \eqref{eq:bd}, and
$\norm{S f(G)^{1/2}}_{\HS}\le\norm S_{\HS}$ since $f(G)$ is a contraction.
Completing the square and using \eqref{eq:bd} gives \eqref{eq:barrier}, namely
\[
 \norm P\norm y^2\ge a b^2-\sqrt2\, b\norm S_{\HS}
      \ge \frac a2 b^2-\frac1a\norm S_{\HS}^2
      \ge \frac a2 d^2-\frac1a\norm S_{\HS}^2 .\qedhere
\]
\end{proof}

In the opening example $G=nR$ and $f(G)=nR/(1+n)$. The repeated
direction now has weight at most one. In general the bound is
independent of $n$. The vector $v$ need only have a nonzero image under
$P$ to give a positive bound for sufficiently small $\norm S_{\HS}$. In particular
$P$ need not be bounded below on the whole space. In the application
$v$ and $P$ will both vary. The quantity to keep uniformly positive
is $\norm{Pv}/\sqrt{1+\norm v^2}$.

\section{Which order of integration gives the required angle?}\label{sec:model}

We seek a compact injective quasinilpotent with dense range whose
polar unitary lies within $1/\sqrt2$ of $I$. Ordinary integration
$V_1$ on $H=L^2[0,1]$ is quasinilpotent because its powers decay
factorially. Can we reduce the angle and preserve quasinilpotence?

Damp the kernel of integration on the positive half-line by
$e^{-\delta t}$, with $\delta>0$. Its Fourier transform is
$(\delta+i\xi)^{-1}$. Taking the principal power of order
$0<\gamma<1$ reduces the absolute argument to at most $\gamma\pi/2$.
The gamma integral identifies the new kernel, since
\[
 \frac1{\Gamma(\gamma)}\int_0^\infty t^{\gamma-1}e^{-(\delta+i\xi)t}\,\dd t
       =(\delta+i\xi)^{-\gamma}.
\]
This suggests removing the damping on the finite interval. For
every $s>0$ put
\[
       (V_s u)(t)=\frac1{\Gamma(s)}\int_0^t(t-x)^{s-1}u(x)\,\dd x .
\]
The multiplier suggests a sector for the numerical range. How can
we pass it to the polar unitary when the positive factor has no
bounded inverse?

\begin{lemma}\label{lem:polar}
For $0<\gamma<1$ put $J_\gamma=\Gamma(1+\gamma)V_\gamma$.
It is a compact injective quasinilpotent contraction with dense
range. Both polar factors in $J_\gamma=L_\gamma B_\gamma$,
$B_\gamma=|J_\gamma|$, preserve real functions. The unitary $L_\gamma$ satisfies
\begin{equation}\label{eq:angle}
  \sigma(L_\gamma)\subset\{e^{i\theta}:|\theta|\le \gamma\pi/2\},
  \qquad \norm{L_\gamma-I}\le 2\sin(\gamma\pi/4).
\end{equation}
\end{lemma}

\begin{proof}
Write $c_\gamma=\Gamma(1+\gamma)$. The kernel of $V_s$ on $(0,1)$
has integral $1/\Gamma(1+s)$, so Young's inequality gives
$\norm{V_s}\le1/\Gamma(1+s)$ and $\norm{J_\gamma}\le1$.
Restricting the kernel of $J_\gamma$ to $t-x\ge\delta$ gives a
Hilbert--Schmidt operator with error at most $\delta^\gamma$
in operator norm. This proves compactness.

In the product $V_sV_t$ with $s,t>0$, the kernel at $(y,x)$ before
division by $\Gamma(s)\Gamma(t)$ is
\[
 \int_x^y(y-z)^{s-1}(z-x)^{t-1}\,\dd z
   =(y-x)^{s+t-1}\frac{\Gamma(s)\Gamma(t)}{\Gamma(s+t)}
      \qquad (0\le x<y\le1).
\]
Here $z=x+(y-x)u$ gives the beta integral. The right side is
integrable in $x$, which justifies the change of order for bounded
functions. Density gives $V_sV_t=V_{s+t}$ on $H$. Consequently
$\norm{J_\gamma^k}\le c_\gamma^k/\Gamma(1+k\gamma)$, whose $k$th
root tends to zero by Stirling's formula.

Both $V_1$ and its adjoint are injective by differentiation. Since
$V_\gamma V_{1-\gamma}=V_{1-\gamma}V_\gamma=V_1$, we have
$\ker V_\gamma=\{0\}$ and $\ran V_\gamma\supset\ran V_1$, which
is dense. The positive operator $B_\gamma$ is injective, so its
range is dense as well. Since $\norm{B_\gamma u}=\norm{J_\gamma u}$,
the isometry $B_\gamma u\mapsto J_\gamma u$ extends to a unitary
$L_\gamma$. Complex conjugation commutes with $J_\gamma$, hence
with $B_\gamma$ by uniqueness of the positive square root, and then
with $L_\gamma$ by density.

\heading{Passing the sector to the unitary}
Insert $e^{-\delta(t-x)}$ in $J_\gamma$ for $\delta>0$ and extend $u$
by zero to $\R$. The corresponding convolution on the line has
Fourier multiplier $c_\gamma(\delta+i\xi)^{-\gamma}$ by the gamma integral,
with Fourier convention $e^{-it\xi}$. Its values lie in the closed
sector of semi-angle $\gamma\pi/2$ about the positive real axis.
By Plancherel the quadratic form of the compression lies in this
convex sector. On $(0,1)$ the $L^1$ error in the kernel is at most
$1-e^{-\delta}$. Young's inequality gives norm
convergence, so $\langle J_\gamma u,u\rangle$ lies in the same sector.

In passing to $L_\gamma$ we cannot cancel $B_\gamma$ from a quadratic form.
In fact the compact injective operator $B_\gamma$ has no bounded inverse.
We shall use only the fact that its quadratic form is strictly
positive at each nonzero vector.

The two bounding half-planes give
$\Re(e^{i\varphi}\langle J_\gamma u,u\rangle)\ge0$ for
$\varphi=\pm(1-\gamma)\pi/2$. With $U_\varphi=e^{i\varphi}L_\gamma$ we obtain
\[
 U_\varphi B_\gamma +B_\gamma U_\varphi^*
     =e^{i\varphi}J_\gamma +(e^{i\varphi}J_\gamma)^*\ge0.
\]
Why does this force $\Re z\ge0$ on the spectrum of $U_\varphi$?
A sum of two products of this form occurred in the trace test.
Indeed, with $D_G=G+I/2$ the integrand defining $\Psi$ in
Section~\ref{sec:orbit} was $K(t)=e^{-tD_G}Pe^{-tD_G}$. Since
$K(t)\to0$, integration of $-K'(t)=D_G K(t)+K(t)D_G$ gives
$D_G\Psi+\Psi D_G=P$. Here we know the sign of the derivative
of $e^{tU_\varphi}B_\gamma e^{tU_\varphi^*}$ at zero. If we can find
a subspace where the exponentials decay, what happens to a
positive quantity that can only increase?

Indeed, let $E$ be the spectral projection of $U_\varphi$ for
$\Re z\le-\delta$, with $\delta>0$. On $\ran E$ write $U'$ for
the restriction of $U_\varphi$ and $B'$ for the compression of $B_\gamma$.
Since $E$ commutes with $U_\varphi$ and its adjoint, compression
gives $U'B'+B'U'^*\ge0$ even if $E$ does not commute with $B_\gamma$.
Hence
\[
 \frac{\dd}{\dd t}\big(e^{tU'}B'e^{tU'^*}\big)
      =e^{tU'}(U'B'+B'U'^*)e^{tU'^*}\ge0 .
\]
For $x\in\ran E$ and $t\ge0$, normality of $U'$ now gives
\[
 0\le\langle B_\gamma x,x\rangle
 \le\langle e^{tU'}B'e^{tU'^*}x,x\rangle
 \le e^{-2\delta t}\norm{B'}\norm x^2 .
\]
Letting $t\to\infty$ gives $B_\gamma^{1/2}x=0$, so $x=0$.
Thus every such spectral projection vanishes. The spectrum of
$U_\varphi$ lies in the closed right half-plane. Undoing both
rotations and intersecting the half-planes gives the inclusion in
\eqref{eq:angle}, whence $\norm{L_\gamma-I}\le2\sin(\gamma\pi/4)$ by the spectral theorem.
\end{proof}

\needspace{8\baselineskip}
\heading{Choosing the order}
For Lemma~\ref{lem:orbit} we need room for a perturbation of the
unitary. By \eqref{eq:angle} it suffices to fix any
\[
  0<\gamma<\frac4\pi\arcsin\frac1{2\sqrt2},\qquad
  \rho_0=2\sin(\gamma\pi/4)<1/\sqrt2 .
\]
Write $J=LB$ for $J_\gamma=L_\gamma B_\gamma$. Thus
$\norm{L-I}\le\rho_0$. The same choice forces $\gamma<1/2$,
since $\sin(\pi/8)>1/(2\sqrt2)$. This has a second consequence
that will explain the form of the estimate in the next section.

For $1\le i\le N$ let $e_i=\sqrt N\,\mathbf 1_{((i-1)/N,i/N)}$.
On the interval supporting $e_i$ the normalization gives
$(Je_i)(t)=\sqrt N\big(t-(i-1)/N\big)^\gamma$. Integrating on
these intervals alone yields
\[
 \sum_{i=1}^N\norm{Je_i}^2
 \ \ge\ N^2\int_0^{1/N} t^{2\gamma}\,\dd t
 \ =\ \frac{N^{1-2\gamma}}{1+2\gamma}\longrightarrow\infty .
\]
Since the list is orthonormal, $J$ is not Hilbert--Schmidt.

\section{From arbitrary perturbations to the orbit estimate}\label{sec:main}

For $J=LB$ as in Lemma~\ref{lem:polar}, suppose we can realize $B$
as $qU$, where $U$ embeds $H$ into $X$ and $q$ maps $X$ onto $H$.
Then $Q=ULq$ satisfies $QU=UJ$. Also, reversing the two factors
$UL$ and $q$ gives $BL$, which is unitarily equivalent to $J$.
What form should a perturbation of $Q$ have if the reversed product
is still to admit the estimate of Lemma~\ref{lem:orbit}?

A perturbation that vanishes on $\ker q$ already factors through
$q$. We need a way to treat the restriction of an arbitrary
perturbation to $\ker q$. A $2$-summing map is useful here because
it factors through a Hilbert space and gives a Hilbert--Schmidt
operator when tested between Hilbert spaces.

For a bounded linear map $D':E\to E'$ let $\pi_2(D')$ be the least constant
in the inequality
\[
 \left(\sum_i\norm{D'x_i}^2\right)^{1/2}
 \le \pi_2(D')\,w_2((x_i)),\qquad
 w_2((x_i))=\sup_{f\in E^*,\,\norm f\le1}
             \left(\sum_i|f(x_i)|^2\right)^{1/2}
\]
over finite lists in $E$, with value $+\infty$ if no finite bound exists.
We call $w_2$ the weak $\ell_2$ norm.
The map is $2$-summing if $\pi_2(D')<\infty$. If $D$ maps a Hilbert
space into $E$ and $E'$ is Hilbert, then
$\norm{D'D}_{\HS}\le\pi_2(D')\norm D$. Indeed, the images under $D$
of an orthonormal list have weak $\ell_2$ norm at most $\norm D$.

\subsection*{What the two rows require}
Suppose for the moment that a perturbation $F$ admits a scalar
$\mu$ such that $(F-\mu I)|_{\ker q}=DA|_{\ker q}$, with $A:X\to\G$ a $2$-summing map into a
separable Hilbert space and $D:\G\to X$ bounded. The difference $F-\mu I-DA$
vanishes on $\ker q$, so it has the form $V_Fq$. We would then have
\[
   I+Q+F=(1+\mu)I+\alpha\beta,\qquad
   \alpha=(UL+V_F,D),\qquad
   \beta=\begin{pmatrix}q\\ A\end{pmatrix}.
\]
Before constructing $X$, let us reverse these factors on
$H\oplus_2\G$ and separate the unperturbed term. We obtain
\[
   \beta\alpha=
   \begin{pmatrix}
        BL & 0\\ 0&0
   \end{pmatrix}
   +\begin{pmatrix}
      qV_F & qD\\
      A(UL+V_F) & AD
    \end{pmatrix}.
\]
The lower row $A\alpha$ is Hilbert--Schmidt, with norm at most
$\pi_2(A)\norm\alpha$. We can make it small if $\pi_2(A)$ is small
and $\alpha$ stays bounded. In the upper row a small operator norm
alone would give too little information. A multiple $\delta$ of a
rank-$m$ orthogonal projection has Hilbert--Schmidt norm
$|\delta|\sqrt m$.

Could we require $qD$ to be Hilbert--Schmidt for all small $D$?
Already for $\G=H$, take $D=\delta U$ with $\delta>0$. Then $qD=\delta B$, and
$B=L^*J$ is not Hilbert--Schmidt by Section~\ref{sec:model}.
Yet this particular change merely puts another multiple of $B$
in the upper row. This suggests asking how much of the row can
be kept with the original factor $B$.

If $q(V_F,D)=BW+S$, the upper row becomes $B((L,0)+W)+S$.
Why does a small operator norm suffice for $W$? On a single
space, replace $L$ by a nearby operator $C$. At $C=L$ we have
$BL=L(L^*BL)$. The factor in parentheses remains
positive when $L$ is replaced by $C$. Since $C$ is invertible for
$\norm{C-L}<1$, we can write
\[
             BC=(C^*)^{-1}(C^*BC),\qquad C^*BC\ge0 .
\]
As $C\to L$, the left factor tends to $(L^*)^{-1}=L$.
We never invert $B$.
We shall use this identity on the direct sum. Only the remainder
$S$ of the upper row needs a small Hilbert--Schmidt norm.

These considerations lead to the following two estimates.
Lemma~\ref{lem:factor} will give the factorization just assumed.

\begin{prop}\label{prop:space}
Let $B$ be the complexification of a positive contraction on a
separable infinite-dimensional real Hilbert space $H_{\R}$. Write $H$ for the
complexification of $H_{\R}$. There exist
a separable complex Banach space $X$, a bounded operator $U:H\to X$ bounded below,
and a bounded surjection $q:X\to H$ with $qU=B$ and $\ker q$ infinite dimensional.
The following estimates hold with a constant $C_X$.
\begin{enumerate}
\item For each $F\in\B(X)$ there is a scalar $\mu\in\C$ with
\begin{equation}\label{eq:all}
       |\mu|+\pi_2\big((F-\mu I)|_{\ker q}\big)\le C_X\norm F.
\end{equation}
\item For any bounded linear map $D:\G\to X$ from a separable complex Hilbert space, there are bounded operators $W,S:\G\to H$ with
\begin{equation}\label{eq:hs}
          qD=BW+S,\qquad \norm W+\norm S_{\HS}\le C_X\norm D.
\end{equation}
\end{enumerate}
\end{prop}

\subsection*{Why restrict the first estimate to the kernel?}
Aznay and Chabbabi \cite[Theorem~3.1(i)]{AC} start with
a diagonal contraction with real entries on complex $\ell^2$ and
obtain a $2$-summing estimate for the
restrictions of compact operators to the kernel of their quotient.
Here $F$ can be any bounded operator. Acuaviva's preprint
\cite[Proposition~3.6]{Acu} states a scalar-plus-$2$-summing
estimate on the whole space constructed there. For our choice of $B$, such a
whole-space estimate would be impossible.

Indeed, apply it to $Q=ULq$. If $Q-\mu I$ were $2$-summing, then
\[
                    (Q-\mu I)U=U(J-\mu I)
\]
and the lower bound on $U$ would imply that $J-\mu I$ is
Hilbert--Schmidt, by testing finite orthonormal lists. Compactness
of $J$ would force $\mu=0$, contrary to the calculation at the end of Section~\ref{sec:model}.
The operator $Q$ vanishes on $\ker q$. We shall now see why
\eqref{eq:all} on this kernel suffices when combined with
\eqref{eq:hs}. Both estimates will be proved on the same space in
Sections~\ref{sec:inputs}--\ref{sec:complex}.

\needspace{11\baselineskip}
\subsection*{Separating the perturbation}
We first extend the summing part from $\ker q$ without assuming
that this kernel is complemented. We adapt the extension and factorization
argument of \cite[proof of Lemma~3.2, pp.~14--15]{AC}. After subtracting
$\mu I$ we keep the bound in terms of $\norm F$, as supplied
by \eqref{eq:all}.

\begin{lemma}\label{lem:factor}
Let $X,q$ be as in Proposition~\ref{prop:space}. For $F\in\B(X)$ put $t=\norm F$. If
$t\le1$, then for any scalar $\mu$ satisfying \eqref{eq:all} we have
\begin{equation}\label{eq:fact}
     F=\mu I+V_Fq+DA,\qquad
     |\mu|+\norm{V_F}\le C_{\mathrm f}t,\qquad
     \norm D+\pi_2(A)\le C_{\mathrm f}\sqrt t,
\end{equation}
where $V_F:H\to X$, $A:X\to\G$, $D:\G\to X$ and $\G$ is a separable
Hilbert space. The constant $C_{\mathrm f}$ depends only on the fixed space and maps.
\end{lemma}

\begin{proof}
If $t=0$, then $\mu=0$ and we may take zero maps. Suppose $t>0$
and put $Y=\ker q$ and $F_Y=(F-\mu I)|_Y$. We use the domination
argument of Pietsch \cite{Pie}. We need the measure on the dual ball
of $X$, since we assume no projection from $X$ onto $Y$.

Let $\mathcal B_*$ be the weak-star compact unit ball of $X^*$.
There is a probability measure $\nu$ on $\mathcal B_*$ with
\begin{equation}\label{eq:domination}
 \norm{F_Y x}^2\le C_X^2t^2\int_{\mathcal B_*}|f(x)|^2\,\dd\nu(f)
                        \qquad(x\in Y).
\end{equation}
To see this, fix a finite list $(x_i)$ in $Y$. The possible vectors
of integrals form the compact convex hull of
$(|f(x_i)|^2)_i$ for $f\in\mathcal B_*$. If the hull missed the
set of vectors with coordinates at least
$\norm{F_Y x_i}^2/(C_Xt)^2$, strict separation would give weights
$\lambda_i\ge0$ such that
\[
 \sup_{f\in\mathcal B_*}\sum_i\lambda_i|f(x_i)|^2
 <\frac1{C_X^2t^2}\sum_i\lambda_i\norm{F_Y x_i}^2 .
\]
The weights are nonnegative since the second set is unbounded
upwards in every coordinate. Hahn--Banach identifies the supremum
with the squared weak $\ell_2$ norm in $Y$ of
$(\sqrt{\lambda_i}x_i)_i$, contradicting \eqref{eq:all}.
For each $x\in Y$ the function $f\mapsto |f(x)|^2$ is continuous
on $\mathcal B_*$. The probability measures on $\mathcal B_*$
form a weak-star compact subset of $C(\mathcal B_*)^*$.
Indeed, by the Riesz representation theorem they are the positive
functionals in its closed unit ball taking the value one at the
constant function one. These conditions are weak-star closed.
Each inequality in \eqref{eq:domination} defines a closed subset
of this compact space. The finite intersection property just
proved gives a single measure for all $x\in Y$.

The evaluation map $J_\nu:X\to L^2(\nu)$, given by
$(J_\nu x)(f)=f(x)$, satisfies $\pi_2(J_\nu)\le1$
since
\[
 \sum_i\norm{J_\nu x_i}_{L^2(\nu)}^2
 =\int_{\mathcal B_*}\sum_i|f(x_i)|^2\,\dd\nu(f)
 \le w_2((x_i))^2 .
\]
Let $\G=\overline{J_\nu Y}$, which is
separable, and let $A_0$ be $J_\nu$ followed by orthogonal projection
onto $\G$. By \eqref{eq:domination} the rule $J_\nu x\mapsto F_Y x$
on $J_\nu Y$ is well defined and extends to $D_0:\G\to X$ of
norm at most $C_Xt$. The projection fixes $J_\nu x$ for $x\in Y$,
so $D_0A_0x=F_Y x$ there. The projection acts in $L^2(\nu)$,
where we can take it to have norm at most one. Hence $\pi_2(A_0)\le1$.
Now $F-\mu I-D_0A_0$ vanishes on $Y$ and has norm $O(t)$. It factors
as $V_Fq$. Indeed, define $V_Fh$ by applying this difference to
any $x$ with $qx=h$. Vanishing on $Y$ gives independence of the lift.
Openness of $q$ permits a choice with $\norm x\le C\norm h$ and
hence gives $\norm{V_F}=O(t)$.

The small factor $D_0$ alone would leave $\pi_2(A_0)$ bounded only
by one in our estimate for the lower row. For $s>0$, replacing
$(A_0,D_0)$ by
$(sA_0,s^{-1}D_0)$ leaves the product unchanged and gives bounds
$s$ and $C_Xt/s$ for $\pi_2(sA_0)$ and $\norm{s^{-1}D_0}$.
Taking $s=\sqrt t$ gives \eqref{eq:fact}.
\end{proof}

\subsection*{The scalar in the Calkin algebra}
The spectral argument will require control of the scalar for every
nearby operator. In fact, as soon as $B$ is compact, the two
estimates determine a scalar on the whole operator algebra.

\begin{prop}\label{prop:scalar}
Suppose $X,q,B$ are as in Proposition~\ref{prop:space} and $B$ is
compact. The scalar $\mu_F$ in \eqref{eq:all} is unique. The map
$F\mapsto\mu_F$ is a continuous unital character, and
\begin{equation}\label{eq:cross}
          (F-\mu_F I)(F'-\mu_{F'}I)\in\mathcal K(X)
                  \qquad (F,F'\in\B(X)),
\end{equation}
where $\mathcal K(X)$ denotes the compact operators. Moreover,
$\mu_F$ is the unique scalar for which $(F-\mu_F I)^2$ is compact and
\begin{equation}\label{eq:weyl}
                      \sigma_W(F)=\{\mu_F\}.
\end{equation}
\end{prop}

\begin{proof}
Choose a scalar as in \eqref{eq:all} for each operator. Applying
Lemma~\ref{lem:factor} after division of both operator and scalar
by $\max(1,\norm F)$ and rescaling, we may write
\[
 F-\mu_F I=\alpha_F\beta_F,\qquad
 \beta_F x=(qx,A_F x),\qquad
 \alpha_F=(V_F,D_F):H\oplus_2\G_F\to X
\]
with $\pi_2(A_F)<\infty$. Consider $\beta_F\alpha_{F'}$.
The upper row $q\alpha_{F'}$ is compact by \eqref{eq:hs} and
compactness of $B$. The lower row $A_F\alpha_{F'}$ is Hilbert--Schmidt
by the orthonormal list estimate preceding Proposition~\ref{prop:space}.
Multiplication on the left by $\alpha_F$ and on the right by
$\beta_{F'}$ proves \eqref{eq:cross}.

Write $[F]$ for the class of $F$ in the Calkin algebra
$\B(X)/\mathcal K(X)$ and put $\mathcal R_F=[F]-\mu_F1$.
By \eqref{eq:cross}, $\mathcal R_F\mathcal R_{F'}=0$ for every pair,
including equal operators. In particular, for $z\ne\mu_F$ we have
\[
 ([F]-z1)^{-1}=(\mu_F-z)^{-1}1-(\mu_F-z)^{-2}\mathcal R_F .
\]
At $z=\mu_F$ the square is zero, so the element cannot be invertible
in this nonzero unital algebra. Thus the spectrum of $[F]$ consists
of $\mu_F$ alone. This argument uses only that $\mathcal R_F^2=0$,
so even the requirement that $(F-\mu_F I)^2$ be compact determines
$\mu_F$.

Every linear combination of the remainders has square zero by the
same product identity. Applying uniqueness to $aF+bF'$ gives
$\mu_{aF+bF'}=a\mu_F+b\mu_{F'}$. Also
\[
 [FF']-\mu_F\mu_{F'}1=\mu_F\mathcal R_{F'}+\mu_{F'}\mathcal R_F
\]
has square zero. This proves multiplicativity. The character takes
the value one at $I$ and is bounded by \eqref{eq:all}.

By Atkinson's theorem, an operator is Fredholm exactly when its
class in the Calkin algebra is invertible. Thus $F-\mu_F I$ is
not Fredholm and
$F-zI$ is Fredholm at every other $z$. Its index there is zero by
local constancy, connectedness of $\C\setminus\{\mu_F\}$ and
invertibility near infinity. This proves \eqref{eq:weyl}.
\end{proof}

\subsection*{Reversing the factors}
\begin{proof}[Proof of Theorem~\ref{th:main} assuming Proposition~\ref{prop:space}]
For the order $\gamma$ fixed in Section~\ref{sec:model}, use
$B,L$ from Lemma~\ref{lem:polar} in Proposition~\ref{prop:space}.
This is possible because $B$ preserves real functions. Put
\[
                    Q=ULq,\qquad T_0=I+Q .
\]
Since $Q^n=U(LB)^{n-1}Lq$ for $n\ge1$, the spectral radius formula
gives $\sigma(Q)=\{0\}$. Also $Q^2=ULBLq$ is compact. We have
$\ker Q=\ker q$ and $\ran Q=UH$. The latter is closed and
infinite dimensional, so $Q$ cannot be compact. Further,
$UH\cap\ker q=\{0\}$ since $qU=B$ is injective. The quotient map $X\to X/UH$ is
therefore injective on
$\ker q$, so $\codim UH=\infty$. In particular $Q$ is neither upper nor lower
semi-Fredholm. It follows that $\sigma_W(T_0)=\{1\}$. The Riesz
projection at $1$ is $I$ and every other translate is invertible.
This verifies all three conditions in \eqref{eq:h}.

We adapt the reversal in \cite[Proposition~3.6]{AC}, keeping the
scalar separate.
By Proposition~\ref{prop:scalar}, every $T\in\B(X)$ has the claimed
unique scalar $\lambda(T)=\mu_T$. Since $Q^2$ is compact, $\mu_Q=0$.
For $T=T_0+F$ with $t=\norm F\le1$, we thus have
$\lambda=\lambda(T)=1+\mu_F$. Use \eqref{eq:fact} and define
\[
 \alpha=(UL+V_F,D):H\oplus_2\G\to X,\qquad
 \beta x=(qx,Ax),\qquad T=\lambda I+\alpha\beta .
\]
The norms of $\alpha,\beta$ are bounded independently of $F$. By \eqref{eq:hs}
applied to $(V_F,D)$, there exist $W_1,S_1:H\oplus_2\G\to H$ such that
\[
           q(V_F,D)=BW_1+S_1,\qquad
           \norm{W_1}+\norm{S_1}_{\HS}=O(\sqrt t).
\]
The lower row of $\beta\alpha$ satisfies
$\norm{A\alpha}_{\HS}\le\pi_2(A)\norm\alpha=O(\sqrt t)$. The upper
row is $(BL,0)+BW_1+S_1$. With $B_0=B\oplus0$, $L_0=L\oplus I_{\G}$,
$W=(W_1,0)^{\mathsf t}$ and $S_0=(S_1,A\alpha)^{\mathsf t}$ we consequently have
\begin{equation}\label{eq:reverse}
       N_F=\beta\alpha=B_0(L_0+W)+S_0,\qquad
       \norm W+\norm{S_0}_{\HS}=O(\sqrt t).
\end{equation}
In particular $N_F$ is compact and $(\alpha\beta)^2=\alpha N_F\beta$ is compact.

\heading{A positive factor for the reversed product}
Apply the identity preceding Proposition~\ref{prop:space} on $H\oplus_2\G$.
When $\lambda\ne0$, the factor next to $B_0$ in $\lambda^{-1}N_F$ is
$\lambda^{-1}(L_0+W)$. We must keep it close enough to $L_0$
that its inverse adjoint still satisfies the strict bound in
Lemma~\ref{lem:orbit}.

Put $u=\sqrt t$. By \eqref{eq:fact} and \eqref{eq:reverse} there
is a fixed $K_0\ge1$ such that
\[
 |\lambda-1|\le K_0u^2,\qquad \norm\beta\le K_0,\qquad
 \norm W+\norm{S_0}_{\HS}\le K_0u .
\]
Assume $K_0u\le1/8$. Put $C_F=\lambda^{-1}(L_0+W)$ and $\delta_F=4K_0u$.
Since $|\lambda-1|\le K_0u^2\le1/8$, we have $|\lambda|^{-1}\le2$.
Thus
\[
 \norm{C_F-L_0}\le|\lambda|^{-1}\big(\norm W+|\lambda-1|\big)
                 \le 2K_0(u+u^2)\le\delta_F\le1/2 .
\]
Hence $C_F$ is invertible. With
\[
       P=C_F^*B_0C_F,\qquad Z=(C_F^*)^{-1},\qquad S=\lambda^{-1}S_0,
\]
we have $\lambda^{-1}N_F=ZP+S$ and $P\ge0$. Here $Z,P,S$ play the roles in Lemma~\ref{lem:orbit}.
In particular $S$ is the full normalized remainder, with both rows
included. We have
\begin{equation}\label{eq:compare}
\begin{gathered}
     \norm{Z-L_0}\le2\delta_F,\qquad \norm S_{\HS}\le2K_0u,\\
     \norm{P-L_0^*B_0L_0}\le(2+\delta_F)\delta_F,\qquad \norm P\le3.
\end{gathered}
\end{equation}
Indeed, $\norm{(C_F^*)^{-1}}\le(1-\delta_F)^{-1}\le2$. Using
$(L_0^*)^{-1}=L_0$ we have
\[
 \begin{aligned}
 Z-L_0&=(C_F^*)^{-1}(L_0^*-C_F^*)L_0,\\
 P-L_0^*B_0L_0&=(C_F^*-L_0^*)B_0 C_F+L_0^*B_0(C_F-L_0).
 \end{aligned}
\]
The bounds follow from $\norm{C_F}\le1+\delta_F$, $\norm{B_0}\le1$
and $\norm P\le(1+\delta_F)^2$.

\heading{A starting ball independent of the perturbation}
The space $\G$ can vary with $F$. The comparison in \eqref{eq:compare}
takes place on the corresponding $H\oplus_2\G$, but
\[
                  L_0^*B_0L_0\beta x=(L^*BLqx,0).
\]
The first coordinate is independent of $F$. We can therefore
choose the centre and radius of the ball before deciding how
small to make the perturbation. Choose
$\rho_0<\rho<1/\sqrt2$ and set $a=1-\sqrt2\rho$.
Take $x_0$ with $qx_0\ne0$. Since $B$ is injective,
$m_0=\norm{L^*BLqx_0}>0$. Choose an open ball $\mathcal U$ about
$x_0$ on which $\norm{L^*BLqx}\ge m_0/2$, and take $R_0\ge1$ bounding
$\norm x$ there. Set
\[
                      d_0=\frac{m_0}{4\sqrt{1+K_0^2 R_0^2}}.
\]
Choose $0<\eps\le1$ so small that whenever $t<\eps$ we have
$K_0u\le1/8$ and
\[
  2\delta_F\le\rho-\rho_0,\qquad (2+\delta_F)\delta_F K_0R_0\le m_0/4,\qquad
                         2K_0u\le ad_0/2 .
\]
Since $\norm{L_0-I}=\norm{L-I}\le\rho_0$, \eqref{eq:compare} gives
$\norm{Z-I}\le2\delta_F+\rho_0\le\rho$ and, for $x\in\mathcal U$,
\[
   \norm{P\beta x}\ge \norm{L^*BLqx}-(2+\delta_F)\delta_F K_0R_0\ge m_0/4.
\]
In particular $\norm{P\beta x}/\sqrt{1+\norm{\beta x}^2}\ge d_0$.
This is the one lower bound in Lemma~\ref{lem:orbit} that must
hold for the same initial ball as the perturbation varies.

The identity $\beta T=(\lambda I+N_F)\beta$ follows directly
from $T=\lambda I+\alpha\beta$. Iterating and dividing by
$\lambda^n$ gives the orbit to which we apply Lemma~\ref{lem:orbit},
namely
\[
              (I+\lambda^{-1}N_F)^n\beta x=\lambda^{-n}\beta T^n x .
\]
Here $v=\beta x$ and $\norm{(I+\lambda^{-1}N_F)^nv}\le
K_0|\lambda|^{-n}\norm{T^nx}$. Thus we need only an upper bound
on $\norm\beta$ to transfer a lower bound back to $X$. For
every $x\in\mathcal U$ and $n\ge1$ we obtain
\[
 3K_0^2|\lambda|^{-2n}\norm{T^nx}^2
       \ge \frac a2d_0^2-\frac1a\norm S_{\HS}^2
       \ge \frac a4d_0^2.
\]
This proves \eqref{eq:uniform} with $c_0=d_0\sqrt a/(2\sqrt3 K_0)$.

\heading{Exclusion of dense orbits}
If $|\lambda|\ge1$, no orbit can visit $\mathcal U$ and later
the open ball of radius $c_0$ about zero. Every tail of a dense
orbit is dense, since removing a finite set from a nonempty open
set leaves a nonempty open set. This excludes hypercyclicity.

Suppose $|\lambda|<1$. If $z\in\sigma(T)\setminus\{\lambda\}$,
then \eqref{eq:weyl} makes $T-zI$ a noninvertible Fredholm operator
of index zero. Surjectivity would force injectivity, so its range
is proper and closed. Hahn--Banach gives a nonzero $f\in X^*$
annihilating that range. Thus $fT=zf$. A dense orbit would have
dense image under $f$ in $\C$. Yet the moduli of $f(T^nx)=z^nf(x)$
are either bounded or tend to infinity. Hence a dense orbit would force $\sigma(T)=\{\lambda\}$ and thus
$\norm{T^n}\to0$ by the spectral radius formula, a contradiction.
\end{proof}

The distinction raised in Section~\ref{sec:intro} is now visible.
Smallness in $\B(X)$ gave us two different estimates on the
Hilbert space. The change next to $B_0$ was small in operator
norm and could be included in the factorization by congruence.
The remaining error was small in Hilbert--Schmidt norm. An
operator norm bound alone would give no such bound on this
error. Thus the Hilbert space argument concerns a restricted
family of products, even though the original neighbourhood
on $X$ allows every bounded perturbation of sufficiently small norm.
\section{Keeping a prescribed quotient while adjoining graphs}\label{sec:inputs}

We turn to Proposition~\ref{prop:space}. Sections~\ref{sec:inputs}--\ref{sec:lift}
work over $\R$. Here $E$ denotes a space at an intermediate step,
and $E_n$ the space at the start of stage $n$.
Write $H_{\R}$ for the real Hilbert space and $B$ also for the real
positive contraction. To obtain \eqref{eq:all} we have to control
$T$ on finite lists in a kernel, for every bounded endomorphism
$T$ of the completed space. Write the list as $x_a=\Lambda e_a$,
where $\Lambda$ maps $\ell_2^d$ into the kernel. Its weak $\ell_2$
norm is $\norm{\Lambda}$, since the coordinates of $\Lambda^* f$
are $f(x_a)$. Thus for each $T$ we seek one scalar $\mu$ for which
$\sum_a\norm{(T-\mu I)\Lambda e_a}^2$ stays bounded as $d$ varies
and $\Lambda$ runs through the contractions.

How can we test the list before knowing $\mu$? For any subspace
containing a vector $x$, the distance of $Tx$ to that subspace is
unchanged when we subtract $\mu x$. We shall adjoin a Euclidean
summand and estimate the distances of $T(\Lambda e_a,e_a)$ to
the graph of $\Lambda$. Two disjoint copies of the Euclidean coordinates will
let us recover the action on the list itself.

Aznay and Chabbabi \cite[Sections~7--9]{AC} preserve a prescribed
quotient by making additions inside its kernel. Acuaviva
\cite[Section~3]{Acu} uses repeated copies of a graph to test
a bounded operator against functionals vanishing on the graph.
We place the graphs in the kernel and repeat each of them with
exactly the same vectors. This will allow us to pass to a limit
on a fixed finite list, even when $T$ is noncompact.

\subsection{How to bound a trace independently of the number of columns}\label{ss:trace}

Write $\Gamma h=(\Lambda h,h)$ for the moment and denote the
eventual space by $X_{\R}$. A functional $f$ vanishing on the
graph gives $f(T\Gamma e_a)=f((T-\mu I)\Gamma e_a)$ for every
$\mu$. To test all the columns together, take a list of such
functionals with $\sum_a\norm{f_a}^2\le1$ and let
$\Phi x=(f_a(x))_{a=1}^d$. Here and in Section~\ref{sec:graph},
$\Phi$ tests a finite list and vanishes on the graph. We have
\[
        \sum_{a=1}^d f_a(T\Gamma e_a)=\tr(\Phi T\Gamma).
\]
Taking the supremum gives the $\ell_2$ norm of the distances to
the graph, as we verify in Section~\ref{sec:graph}. Even the bounds
$|f_a(T\Gamma e_a)|\le \norm{f_a}\norm T\norm\Gamma$
would give us only $\sqrt d\,\norm T\norm\Gamma$ on summing. Can a larger matrix give a better bound?

Use $L_p^N$ for $\R^N$ with uniform probability measure. All orthogonality and
adjoints between these coordinate spaces use the normalized inner product. For a
subspace $V$ write $V_p$ for $V$ with the induced $L_p^N$ norm. In particular
$(L_1^N)^*=L_\infty^N$ under the pairing
$\langle x,y\rangle_N=N^{-1}\sum_{t=1}^N x(t)y(t)$.
The ordinary coordinate vector $e_t$ has $L_1^N$ norm $1/N$.
Consequently every $A:L_1^N\to L_\infty^N$ satisfies
\[
    |\tr A|\le\sum_{t=1}^N |(Ae_t)(t)|
         \le \sum_{t=1}^N \norm A\norm{e_t}_1=\norm A .
\]
Thus we could afford an arbitrarily large matrix $Y_jTC_j$ if
$C_j:L_1^{N_j}\to X_{\R}$ and $Y_j:X_{\R}\to L_\infty^{N_j}$
had uniformly bounded norms. We want a copy of our original trace
inside it. What should happen on the extra coordinates?

Let $I_j$ carry $\ell_2^d$ isometrically onto a subspace $H_j$
of $L_2^{N_j}$. We ask that $C_j I_j=\eta\Gamma$ for a fixed
$\eta>0$. The other diagonal entries can be eliminated at either
end of the product. Split $H_j^\perp=W_j\oplus R_j$ orthogonally.
Let $C_j$ vanish on $W_j$ and require $Y_j$ to have zero
component in $R_j$. In the order $W_j,H_j,R_j$ we then have
\[
 Y_jTC_j=
 \begin{pmatrix}
  0 & * & * \\
  0 & \eta I_j^*Y_jT\Gamma & * \\
  0 & 0 & 0
 \end{pmatrix},
 \qquad
 \tr(Y_jTC_j)=\eta\tr(I_j^*Y_jT\Gamma),
\]
where the middle coordinates are identified by $I_j$.
To recover the desired trace it suffices that $I_j^*Y_j$ approach
$\Phi$ on the $d$ fixed vectors $T\Gamma e_a$.

We now see two overlapping subspaces. We prescribe $C_j$ on
$V_j=W_j\oplus H_j$, and $Y_j$ takes values there. To specify
the middle component of $Y_j$ and kill its last component we
prescribe the adjoint on $S_j=H_j\oplus R_j$. In each case we have to
bound $\norm{I_j^*z}_2$ by a constant times $\norm z_1$.
Since $\norm{I_j^*z}_2\le\norm z_2$, it suffices to compare the
two norms on $V_j$ and $S_j$ separately.

The new coordinates must also work with each earlier choice,
indexed by $i<j$. A map defined on $V_j$ with values in $V_i$
must sometimes be extended with its range still in $V_i$.
At other steps we must correct a map without changing its
values on $V_i$. If the correction is $K$, then $K|_{V_i}=0$
says exactly that $K^*$ takes values in $V_i^\perp=R_i$.
This time the data for $K^*$ will be prescribed on $S_j$. Section~\ref{sec:graph} derives these two
extension problems in detail.

Extending the scalar coordinates separately by Hahn--Banach would
give an extension into the whole $L_\infty^{N_i}$. The resulting map need
not have the prescribed range. The point of choosing the new plane at random
is that, for each fixed earlier target, one can meet
the range constraint at a cost bounded independently of the
dimensions. Appendix~\ref{app:extension} expresses this in terms of
distances between matrices.

\needspace{19\baselineskip}
\begin{theorem}[Adapted from Aznay and Chabbabi {\cite[Lemma~7.1(i),(ii)]{AC}}]\label{in:ac}
There are numerical constants $0<\kappa\le1$ and $M\ge1$ with the
following property. For $i<j$ let
$L_2^{N_i}=W_i\oplus H_i\oplus R_i$ be any finite list of orthogonal
decompositions. Put $V_i=W_i\oplus H_i$, $S_i=H_i\oplus R_i$ and
suppose that $\norm z_1\ge\kappa\norm z_2$ on both spaces for each $i<j$.
The list may be empty.

For every integer $d_j\ge1$ there are arbitrarily large even $N_j$,
an orthogonal decomposition and an onto isometry
\[
 L_2^{N_j}=W_j\oplus H_j\oplus R_j,\qquad
 I_j:\ell_2^{d_j}\longrightarrow H_j
\]
such that $V_j=W_j\oplus H_j$ has dimension $N_j/2$ and, writing
$S_j=H_j\oplus R_j$, we have the following properties.
\begin{enumerate}
\item $\norm z_1\ge\kappa\norm z_2$ on both $V_j$ and $S_j$.
\item For $i<j$, every operator of either type
\[
      (S_j)_1\longrightarrow(R_i)_\infty,\qquad
      (V_j)_1\longrightarrow(V_i)_\infty
\]
extends to $L_1^{N_j}$ with the indicated target and norm at most $M$ times its original norm.
\end{enumerate}
\end{theorem}

\begin{proof}
We use Theorem~\ref{th:random}, proved in Appendix~\ref{app:extension}.
For a uniformly distributed $k$-plane $V$ in $\R^N$ with
$N/3\le k\le3N/5$, the comparison $\norm v_1\ge\kappa\norm v_2$
holds on $V$ with probability tending to one. For each fixed
$W\subset\R^m$ satisfying the same comparison, with probability
tending to one every operator $V_1\to(W^\perp)_\infty$ extends to
$L_1^N$ with norm at most $M=M(\kappa)$ times its original norm.
The constant is independent of $m$. We fix $\kappa$ and $M$ in
this order.

Fix the earlier decompositions and $d_j$. For even $N\ge10d_j$
take a uniformly distributed orthonormal basis of $L_2^N$, obtained
by multiplying the columns of a Haar orthogonal matrix by $\sqrt N$.
The successive groups of $N/2-d_j,d_j,N/2$ vectors span
$W_j,H_j,R_j$, respectively. The middle group defines $I_j$.
The spaces $V_j$ and $S_j$ are individually uniform planes of
dimensions $N/2$ and $N/2+d_j$. Both lie in the required range.

The two choices of the fixed space in Theorem~\ref{th:random}
are as follows.
\[
\begin{array}{ccc}
 \text{new domain}&\text{fixed space }W&\text{target }(W^\perp)_\infty\\
 \midrule
 (S_j)_1 & V_i & (R_i)_\infty\\
 (V_j)_1 & R_i & (V_i)_\infty
\end{array}
\]
Indeed $R_i\subset S_i$ inherits the comparison, and the other
fixed space $V_i$ has it by assumption. Each $N_i$ stays fixed
as $N$ grows. The sum of the failure probabilities of the two norm
comparisons and the $2(j-1)$ extension estimates tends to zero.
For all sufficiently large even $N$, a single choice therefore
satisfies every requirement. No independence between the new
planes is needed.
\end{proof}

The strict inequality $i<j$ matters. For $N=N_j$ and $V=V_j$,
the identity $V_1\to V_\infty$ has norm at most $\sqrt N/\kappa$.
Any extension into $V$ is a projection $P$ of trace $N/2$. But
$|\tr P|\le N\max_{s,t}|P_{st}|=\norm{P:L_1^N\to L_\infty^N}$.
Thus one cannot include $i=j$ in the second extension with a
uniform constant.

\subsection{Making the quotient onto and lifting sums of signs}\label{ss:initial}

We want $q_{\R}U_{\R}=B$, even when $B$ has small range. Why not
add another copy of $H_{\R}$ and send it identically onto $H_{\R}$?
Its inclusion $D$ would remain a bounded linear right inverse of
$q_{\R}$ under all our isometric enlargements. For the compact $B$ of
Section~\ref{sec:model}, the real version of \eqref{eq:hs} would then
give $I=BW+S$ with both terms compact, which is impossible in infinite
dimension. Thus for this $B$ we need a surjection with controlled
individual lifts and no bounded linear right inverse. For a general
$B$ the latter restriction can disappear. If $B=I$, the prescribed
embedding itself is a right inverse.

Choose a sequence $(h_\nu)$ dense in the unit sphere of $H_{\R}$
and let $s:\ell_1\to H_{\R}$ send $e_\nu$ to $h_\nu$. Every $h$
has a lift of norm at most $2\norm h$. Indeed, from each nonzero
residual $r$ subtract $\norm r\,h_\nu$ with
$\norm{r/\norm r-h_\nu}\le1/2$. The residuals tend to zero and
the coefficients have sum at most $2\norm h$. Collecting repeated
indices gives a vector in $\ell_1$ mapped to $h$. Since
$\norm{sa}\le\sum_\nu |a(\nu)|$, the choice
\[
 E_1=H_{\R}\oplus_1\ell_1,\qquad U_{\R}h=(h,0),\qquad
 q_1(h,a)=Bh+sa
\]
gives a contractive surjection $q_1$ with $q_1U_{\R}=B$.

In the construction below only the initial space $E_1$ contributes
to the quotient. To prove the real form of \eqref{eq:hs}, we shall
have to separate terms of the form $Bh_i'$ from terms of the
form $sa_i$. The first terms already contain $B$. What estimate
on the second terms would help us obtain a Hilbert--Schmidt remainder?

For a Hilbert--Schmidt operator $S:\G_{\R}\to H_{\R}$, vectors
$z_1,\ldots,z_d\in\G_{\R}$ and an orthonormal list $u_1,\ldots,u_d$
in $H_{\R}$, Cauchy--Schwarz applied to $\langle z_i,S^*u_i\rangle$ gives
\[
 \left|\sum_i\langle Sz_i,u_i\rangle\right|
 \le \left(\sum_i\norm{z_i}^2\right)^{1/2}\norm S_{\HS}.
\]
In Section~\ref{sec:lift} we shall test the terms $sa_i$ in just
this way. For any $a_1,\ldots,a_d\in\ell_1$, expanding first in
the coordinate $\nu$ gives
\[
 \left|\sum_i\langle sa_i,u_i\rangle\right|
 \le \sum_\nu
 \left(\sum_i|a_i(\nu)|^2\right)^{1/2}
 \left(\sum_i|\langle se_\nu,u_i\rangle|^2\right)^{1/2}
 \le \sum_\nu\left(\sum_i|a_i(\nu)|^2\right)^{1/2}.
\]
The last step is Bessel's inequality for the unit vector $se_\nu$.

Do estimates on individual lifts suffice?
If $a_i=e_i$, the two expressions on the left below equal $\sqrt d$ and $d$, respectively.
The same loss arises even when we can choose the lifts.
Take $sa_i=u_i$ with $\norm{a_i}_1\le2$. Then
\[
 \left(\sum_i\norm{a_i}_1^2\right)^{1/2}\le2\sqrt d,
 \qquad
 \sum_\nu\left(\sum_i|a_i(\nu)|^2\right)^{1/2}\ge d,
\]
because $\sum_i\langle sa_i,u_i\rangle=d$ in the Bessel estimate.
Even the best separate choices cannot remove this discrepancy.
We must sum over $\nu$ \emph{after} taking the Euclidean norm in
the list index $i$.

Which operation puts the two sums in this order? A \emph{sign sum}
is a function $\epsilon\mapsto\sum_i\epsilon_i z_i$ on a finite
cube of independent symmetric signs. For our vectors in $\ell_1$,
\[
 \E\norm{\sum_i\epsilon_i a_i}_1
 =\sum_\nu\E\left|\sum_i\epsilon_i a_i(\nu)\right|.
\]
For each $\nu$ the scalar sign sum has second moment $\sum_i|a_i(\nu)|^2$.
It remains to compare its square root with the first absolute moment.

We shall also need the comparison for the Hilbert coordinate.
For $\Theta=\sum_i\epsilon_i y_i$ in a real Hilbert space,
orthogonality gives $\E\norm\Theta^2=\sum_i\norm{y_i}^2$. Expanding
the square of $\norm\Theta^2$ gives
\[
 \E\norm\Theta^4=\left(\sum_i\norm{y_i}^2\right)^2+
                4\sum_{i<j}\langle y_i,y_j\rangle^2
          \le3\left(\E\norm\Theta^2\right)^2.
\]
H\"older's inequality applied to
$\norm\Theta^2=\norm\Theta^{2/3}\norm\Theta^{4/3}$ gives
\[
 \E\norm\Theta^2\le(\E\norm\Theta)^{2/3}(\E\norm\Theta^4)^{1/3}.
\]
Inserting the fourth moment bound gives
$(\E\norm\Theta^2)^{1/2}\le\sqrt3\,\E\norm\Theta$,
with the zero case immediate.
Applying this to the real sign sum at each coordinate gives
\[
 \sum_\nu\left(\sum_i|a_i(\nu)|^2\right)^{1/2}
 \le\sqrt3\,\E\norm{\sum_i\epsilon_i a_i}_1 .
\]
This also shows why the map through which we lift matters.
If $sa_i=u_i$, the expected norm of the lifted sign sum is at
least $d/\sqrt3$, whereas $\norm{\sum_i\epsilon_i u_i}=\sqrt d$.
In particular, a bounded linear right inverse of $s$ would give
a contradiction by applying it to these sums for arbitrarily
large $d$.

Our starting vectors in Section~\ref{sec:lift} will already be in
$X_{\R}$. We need to lift their sum back through the successive
enlargements to recover the initial coordinates. At a single
quotient step this will require lifting a sign sum from
$L_1^{N_j}/V_j$ to $L_1^{N_j}$. Choosing representatives separately
at the points of the sign cube need not give a sign sum. The
following case of Pisier's lifting theorem gives us lifts of the
coefficients. Pisier
\cite[Proposition~2.1 and the paragraph following it]{Pi} relates
this form to his earlier result \cite{Pi82}.

\begin{theorem}[Pisier {\cite[Proposition~2.1]{Pi}}]\label{in:pi}
Let $E$ be a finite-dimensional real Banach space and let $V\subset E$ admit a
Hilbert norm satisfying $\norm v_E\le |v|\le\kappa^{-1}\norm v_E$ for $v\in V$. Then
for every finite family $\bar z_i\in E/V$ there are lifts $z_i\in E$ such that
\[
              \E\norm{\sum_i\epsilon_i z_i}
           \le C_L\,\E\norm{\sum_i\epsilon_i\bar z_i}.
\]
One may take $C_L=\sqrt7(1+6/\kappa)$.
\end{theorem}

\begin{proof}
Put $x=\sum_i\epsilon_i\bar z_i$. Choose pointwise representatives
$f$ of $x$ with $\norm f_E=\norm x_{E/V}$ at each point of the cube.
Such minima exist in finite dimensions. Put $z_i=\E(\epsilon_i f)$
and $P_1f=\sum_i\epsilon_i z_i$. The quotient of $z_i$ is $\bar z_i$.
Thus $g=f-P_1 f$ takes its values in $V$. This puts all the unwanted
terms in the one subspace where we have a Hilbert norm.

Expand in the orthonormal Walsh functions
$w_A=\prod_{i\in A}\epsilon_i$, indexed by subsets of the coordinate
set. The function $g$ has no terms with $|A|=1$.
We want an averaging operator that acts by one scalar on the
linear terms and by scalars uniformly separated from it on all
the other terms. Independent changes of sign with a bias give
a multiplier depending only on $|A|$. Define
$Nf(\epsilon)=\E_\omega f((\epsilon_i\omega_i)_i)$ with independent
signs $\omega_i$ of mean $1/2$. This is an average of isometries on
$L^2(E)$ and multiplies $w_A$ by
$\E_\omega\prod_{i\in A}\omega_i=2^{-|A|}$. Hence
$(N-I/2)f=(N-I/2)g$. On all degrees occurring in $g$ the multiplier
of $N-I/2$ has modulus at least $1/4$. Parseval in the Hilbert norm
of $V$ gives
\[
 \norm g_{L^2(E)}\le4\kappa^{-1}\norm{(N-I/2)f}_{L^2(E)}
              \le6\kappa^{-1}\norm f_{L^2(E)}.
\]
It remains to bound the second moment of $\norm x$ in terms of its first moment.

Set $r=\|x\|$ and $\sigma^2=\sup_{\|h\|\le1}\sum_i|h(\bar z_i)|^2$ over real dual
functionals. For every such $h$, the sign sum $h(x)$ satisfies
$(\E|h(x)|^2)^{1/2}\le\sqrt3\,\E|h(x)|\le\sqrt3\,\E r$ by the
moment calculation above. Taking the supremum gives
$\sigma\le\sqrt3\,\E r$. With $r^{(i)}$ denoting the value of $r$ after flipping the
$i$th sign, scalar Walsh expansion gives
\[
 \Var r\le\tfrac14\sum_i\E(r-r^{(i)})^2
        =\tfrac12\sum_i\E (r-r^{(i)})_+^2\le2\sigma^2 .
\]
The first sum with its prefactor counts each nonconstant coefficient squared with
multiplicity equal to its degree. The equality follows by flip symmetry. For the
last step fix the point $\epsilon$ and choose $h$ of norm at most one with
$h(x(\epsilon))=r$, taking $h=0$ if $r=0$. Use this same functional for all flips.
Then $(r-r^{(i)})_+\le2|h(\bar z_i)|$. Consequently $\|r\|_2\le\sqrt7\E r$. Since
$P_1f=f-g$ and $\norm f_{L^2(E)}=\norm r_2$, the result follows.
\end{proof}

\needspace{12\baselineskip}
We use Theorem~\ref{in:pi} with $E=L_1^{N_j}$ and $V=V_j$.
The required Hilbert norm is $\norm{\cdot}_2$ by
Theorem~\ref{in:ac} and Cauchy--Schwarz. The lifting of functionals
in Section~\ref{sec:graph} and the lifting of sign sums in
Section~\ref{sec:lift} will both require a small coefficient.
In both arguments the estimate at a quotient step contains a term
proportional to the bound at the preceding step. To keep the same
bound throughout, we shall make this term at most half the bound
and use the other half for the new contribution. For this purpose
it suffices to take $\eta>0$ so that, with $\tau=2\eta/\kappa$,
\begin{equation}\label{eq:small}
     (1+M)\tau\le \tfrac12,\qquad (1+C_L)\tau\le\tfrac12 .
\end{equation}

\subsection{Two ways to enlarge the space}\label{ss:enlarge}

Starting with $E_1$ and $q_1$ from Section~\ref{ss:initial}, we
shall enlarge the space isometrically. The first operation supplies
the coordinates for a graph. The second realizes its columns as
images of vectors in an $L_1$ space.

\heading{Euclidean step}
Given the current space $E$ with quotient $q_E$, form $E\oplus_1 H'$
for a finite-dimensional Euclidean space $H'$. Extend the quotient
by zero on $H'$.

\heading{Quotient step}
We use the construction of Kislyakov \cite[Lemma~1]{Ki}, in the
contractive case. See also Pisier \cite[proof of Theorem~2.2]{Pi}.
Its purpose here is to realize a prescribed map
$\Gamma_j:\ell_2^{d_j}\to\ker q_E$ of norm at most two on the
middle coordinates of a new $L_1^{N_j}$. Given the data at index $j$
from Theorem~\ref{in:ac}, put
\[
       A_j=\eta \Gamma_j I_j^*|_{V_j},\qquad
       E^+=(E\oplus_1 L_1^{N_j})/
                    \{(A_jv,-v):v\in V_j\}.
\]
Since $\norm{I_j^*v}_2\le\norm v_2\le\kappa^{-1}\norm v_1$ on $V_j$, we have
$\norm{A_j:(V_j)_1\to E}\le\tau$. For the class $[x,y]$ the norm is
\begin{equation}\label{eq:quot}
        \norm{[x,y]}=\inf_{v\in V_j}\big(\norm{x-A_jv}+\norm{y+v}_1\big).
\end{equation}
Since $\tau\le1$, the expression for $[x,0]$ is at least $\norm x$
and equality holds at $v=0$. We identify $E$ with its isometric
image. As $q_E A_j=0$, the rule $q_{E^+}[x,y]=q_E x$ is well defined,
and \eqref{eq:quot} makes it contractive. The contraction $C_j y=[0,y]$ satisfies
\begin{equation}\label{eq:cj}
        C_j|_{V_j}=A_j,\qquad C_j W_j=0,\qquad C_j I_j=\eta \Gamma_j .
\end{equation}
We shall repeatedly extend maps on $E$ across this quotient.
Given bounded maps $Y$ on $E$ and $\Xi$ on $L_1^{N_j}$ with a
common target, the rule $[x,y]\mapsto Yx+\Xi y$ is well defined
exactly when $\Xi|_{V_j}=YA_j$, since this is precisely the condition
that the rule annihilate $(A_jv,-v)$. In that case
\[
 \norm{Yx+\Xi y}=\norm{Y(x-A_jv)+\Xi(y+v)}
 \le\max(\norm Y,\norm\Xi)(\norm{x-A_jv}+\norm{y+v}_1).
\]
Taking the infimum in \eqref{eq:quot} gives the required bound.

\subsection{Which graphs to repeat}

To recover the trace in Section~\ref{ss:trace} we shall need to
approximate the vectors $T\Gamma e_a$ by vectors already present
before a quotient step for $\Gamma$. We cannot predict when a
given approximation will be available. We therefore return to
the same graph at arbitrarily late stages. The index $n$ counts
stages and $j$ counts quotient steps across all stages.

\needspace{19\baselineskip}
\begin{definition}[The spaces $X_{\R}$ and $X$]\label{def:space}
Use the two operations of Section~\ref{ss:enlarge}. Repeat
steps \textup{(2)} and \textup{(3)} for $n=1,2,\ldots$.
\begin{enumerate}
\item \emph{Initial data.}
Fix $\kappa$ and then $M=M(\kappa)$ as in Theorem~\ref{in:ac}.
With $C_L=\sqrt7(1+6/\kappa)$ from Theorem~\ref{in:pi}, take
\[
   \eta=\frac{\kappa}{4(1+\max\{M,C_L\})}.
\]
Then $\tau=2\eta/\kappa$ satisfies \eqref{eq:small}. These constants
remain fixed throughout. Take $E_1,q_1,U_{\R}$ from
Section~\ref{ss:initial}, writing $q_{E_1}=q_1$. Start with an empty list of orthogonal decompositions.

\item \emph{The new graphs at stage $n$.}
Given $E_n$ and its quotient $q_{E_n}$, adjoin
$H^{(n)}=\ell_2^{2n}$ by a Euclidean step, with inclusion $J_n$.
For each $1\le d\le 2n$ choose a countable norm-dense family of pairs
\begin{equation}\label{eq:pairs}
 \Lambda:\ell_2^d\to E_n\cap\ker q_{E_n},\quad \norm\Lambda\le1,
 \qquad \iota:\ell_2^d\to H^{(n)}\quad\text{a linear isometry}.
\end{equation}
Enumerate these families together in a single sequence $\mathcal L_n$.
The \emph{graph map} of a pair is $\Gamma=\Lambda+J_n\iota$, and
its \emph{graph} is $\ran\Gamma$. The sum norm gives
\begin{equation}\label{eq:graph}
     \norm{\Gamma h}=\norm{\Lambda h}+\norm h_2,\qquad q\Gamma=0 ,
\end{equation}
where $q$ is the current quotient. The isometric inclusions and
compatible quotients preserve both identities at every later step.

\item \emph{The quotient steps at stage $n$.}
Take the first $n$ entries of each of
$\mathcal L_1,\ldots,\mathcal L_n$ in order, one list at a time.
For each entry use the next index $j$, starting at $1$ and
continuing the count from stage to stage. Set $\Gamma_j=\Gamma$
for this entry and let $d_j$ be its domain dimension.
With all the decompositions for $i<j$ fixed, choose an even
$N_j\ge10d_j$ larger than every previous $N_i$, a decomposition $W_j\oplus H_j\oplus R_j$ of
$L_2^{N_j}$ and an isometry $I_j$ as in Theorem~\ref{in:ac}.
Perform the quotient step with $A_j=\eta\Gamma_j I_j^*|_{V_j}$
on the current space. Keep the decomposition for every subsequent
choice. We call $j$ an \emph{occurrence} of $\Gamma$.
After these $n^2$ steps write $E_{n+1}$ for the resulting space
and $q_{E_{n+1}}$ for its quotient.

\item \emph{Completion and complexification.}
Let $X_{\R}$ be the completion of $\bigcup_n E_n$ and $q_{\R}$
the continuous extension of the compatible quotients. Set
$X=X_{\R}+iX_{\R}$ with
\[
       \norm{x+iy}_X=\sup_{\phi\in\R}
                        \norm{x\cos\phi-y\sin\phi}_{X_{\R}} .
\]
Let $U$ and $q$ be the complex linear extensions of $U_{\R}$
and $q_{\R}$, respectively.
\end{enumerate}
\end{definition}

\heading{Why the induction continues}
Each $E_n$ is separable since $E_1$ is separable and each stage
adds only finitely many finite-dimensional spaces before taking
quotients. The maps in \eqref{eq:pairs} have finite-dimensional
domain, so the spaces of pairs are separable in operator norm.
At each occurrence \eqref{eq:graph} gives $\norm{\Gamma_j}\le2$
and places its range in the current kernel. The earlier
decompositions form a finite list, and each satisfies both norm
comparisons of Theorem~\ref{in:ac}. Thus we may choose the next
decomposition with both extension estimates for \emph{every}
$i<j$. Only finitely many earlier spaces enter each choice.

Entry $t$ of $\mathcal L_m$ occurs at every stage
$n\ge\max\{m,t\}$. Its vectors $\Gamma e_a$ are identical at
all these occurrences, though each uses fresh coordinates.
The completion is separable, $U_{\R}$ is still isometric
and $q_{\R}U_{\R}=B$. The map $q_{\R}$ remains contractive by
continuity and onto by the initial lifts. Its kernel contains all
$J_n H^{(n)}$, so is infinite dimensional. Moreover
\begin{equation}\label{eq:denseker}
       \overline{\bigcup_n(E_n\cap\ker q_{\R})}=\ker q_{\R}.
\end{equation}
Indeed, if $x\in\ker q_{\R}$ and $y\in E_n$ satisfy
$\norm{x-y}<\delta$, then $\norm{q_{\R}y}<\delta$. Subtracting
a lift of $q_{\R}y$ in $E_1$ of norm at most $2\delta$ gives a
point of $E_n\cap\ker q_{\R}$ within $3\delta$ of $x$.
It remains to verify the two operator estimates, first over
$\R$ and then for the complex norm in Definition~\ref{def:space}.

\needspace{13\baselineskip}
\heading{A graph and its occurrences}
Fix one entry of $\mathcal L_n$. As its occurrence index $j$ increases,
the first three rows below stay fixed. Each occurrence supplies new
coordinates for the same vectors.
\begin{center}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}ll@{}}
\toprule
Notation & Role in the construction\\
\midrule
$E_n,\ H^{(n)},\ J_n$ & Initial space of stage $n$, new summand and its inclusion\\
$\Lambda,\ \iota$ & List in the kernel and isometry into $H^{(n)}$\\
$\Gamma=\Lambda+J_n\iota$ & Graph map on $\ell_2^d$\\
\midrule
$W_j,\ H_j,\ R_j$ & Orthogonal summands of $L_2^{N_j}$ at occurrence $j$\\
$I_j:\ell_2^d\to H_j$ & Isometry onto the middle summand\\
$V_j=W_j\oplus H_j$ & Subspace on which $C_j$ must agree with $A_j$\\
$S_j=H_j\oplus R_j$ & Subspace on which we shall prescribe an adjoint\\
$A_j:(V_j)_1\to\ker q$ & Map $\eta\Gamma I_j^*$ on $V_j$ prescribing the quotient step\\
$C_j:L_1^{N_j}\to X_{\R}$ & Map satisfying $C_jW_j=0$ and $C_jI_j=\eta\Gamma$\\
\bottomrule
\end{tabular}
\end{center}

\needspace{9\baselineskip}

\section{Testing arbitrary operators on the kernel}\label{sec:graph}

Let $T$ be any bounded operator on $X_{\R}$. Fix a graph map
$\Gamma=\Lambda+J_n\iota$ from the list at stage $n$. At each
occurrence $j$, \eqref{eq:cj} gives the first map $C_j$ in the
trace calculation of Section~\ref{ss:trace}. It remains to construct
$Y_j:X_{\R}\to(V_j)_\infty$ with a bound independent of $d$ and
$j$. We want $I_j^*Y_j$ to approach $\Phi$ on the vectors
$T\Gamma e_a$. These need not belong to any finite stage. We shall obtain equality with $\Phi$ on the entire space
preceding occurrence $j$. Repeating the same graph then allows
us to approximate each $T\Gamma e_a$ by an earlier vector.

We use the trace argument of
\cite[Lemmas~3.2 and 3.3]{Acu} and \cite[Lemmas~8.1 and 8.2, proof of Proposition~8.3]{AC}.
We give the construction because the initial space here is infinite
dimensional and the graphs lie in a prescribed kernel.

\subsection{Lifting functionals that vanish on a graph}

Fix an occurrence $j$ of $\Gamma$ and a bounded linear map
$\Phi=(f_a)_{a=1}^d:X_{\R}\to\ell_2^d$ with
\[
                  \sum_a\norm{f_a}^2\le1,\qquad \Phi \Gamma=0.
\]
If $E^-$ is the space just before occurrence $j$, we need a map
$Y^0:E^-\to(V_j)_\infty$ such that
\begin{equation}\label{eq:y}
         I_j^*Y^0=\Phi|_{E^-},\qquad Y^0\Gamma=0,\qquad
         \norm{Y^0}\le b_*=(2M+2)/\kappa .
\end{equation}
Indeed, $I_j^*Y^0\Gamma=0$ would leave the $W_j$ component
undetermined. To extend $Y^0$ by zero on the new coordinate at
step $j$, \eqref{eq:cj} requires $Y^0A_j=0$, equivalently $Y^0\Gamma=0$. We arrange the
full vanishing when $H^{(n)}$ is adjoined, as in \cite[Lemma~3.2]{Acu}.

Here is the induction we use. At every intermediate space $E$ before
step $j$ we construct $Y_E:E\to(V_j)_\infty$. For any preceding space
$E'$ the restriction of $Y_E$ to $E'$ must be $Y_{E'}$. Throughout,
\[
 I_j^*Y_E=\Phi|_E,\qquad
 \norm{Y_E}\le
 \begin{cases}
 b_0=2M/\kappa &\text{up to and including }E_n,\\
 b_* &\text{after the Euclidean step at stage }n .
 \end{cases}
\]
As soon as $E$ contains $E_n\oplus_1 H^{(n)}$, we require $Y_E\Gamma=0$.
There is one rule for the initial space and ordinary Euclidean steps,
one for every quotient step $i<j$, and one change at the Euclidean
step of stage $n$.

\heading{The initial space and ordinary Euclidean steps}
On a Hilbert summand $H'$ with inclusion $J'$ and orthonormal basis $(u_l)$, use
Hahn--Banach to extend from $(S_j)_1$ to $L_1^{N_j}$ the functionals
\[
             y\longmapsto\langle I_j^*y,\Phi J'u_l\rangle .
\]
The norm of the $l$th functional is at most
$\kappa^{-1}\norm{\Phi J'u_l}_2$ by Theorem~\ref{in:ac}.
The representing vectors $z_l$ in $L_\infty^{N_j}$ belong to $V_j$ because the
functionals vanish on $R_j$. They satisfy $I_j^*z_l=\Phi J'u_l$ and
\[
          \sum_l\norm{z_l}_\infty^2
          \le \kappa^{-2}\sum_l\norm{\Phi J'u_l}_2^2
          \le \kappa^{-2}\sum_a\norm{f_a}^2\le\kappa^{-2}.
\]
Here we used Parseval on each functional $f_aJ'$. Thus $u_l\mapsto z_l$ gives a lift
of norm at most $1/\kappa$, also for the infinite initial Hilbert summand. On the
initial $\ell_1$ use the same scalar extension for each basis vector separately. The
uniform norm bound suffices there. These two maps together lift $\Phi|_{E_1}$ on the
$\ell_1$-sum. At an ordinary Euclidean step the same construction on the
new summand extends the preceding lift without increasing its
prescribed bound. All earlier values, including any required
vanishing, are preserved.

\heading{Crossing earlier quotient steps}
Suppose $i<j$ and $Y$ is the lift immediately before step $i$ with current bound $b$
equal to $b_0$ or $b_*$. We need $\Xi:L_1^{N_i}\to(V_j)_\infty$ with
\begin{equation}\label{eq:z}
      \Xi|_{V_i}=YA_i,\qquad I_j^* \Xi=\Phi C_i,\qquad \norm \Xi\le b .
\end{equation}
The first equality is the condition for passage to the quotient.
The second prescribes a component of the range. A direct application
of Theorem~\ref{in:ac} would require us to extend a map from
$(V_i)_1$ into $(V_j)_\infty$. The theorem supplies extensions in
the opposite order of the indices.

To see how to reverse the order, first allow the extension to take
values anywhere in $L_\infty^{N_j}$. Hahn--Banach gives such an
extension coordinate by coordinate. A correction $L$ to this map
preserves the values on $V_i$ precisely when
\[
          L|_{V_i}=0\quad\Longleftrightarrow\quad
          \ran L^*\subset V_i^\perp=R_i .
\]
Which values of the adjoint do we need to correct? Regard $\Xi$
as a map into $L_\infty^{N_j}$. The identity
$I_j^*\Xi=\Phi C_i$ determines $\Xi^*$ on $H_j$, while
$\ran\Xi\subset V_j$ requires $\Xi^*$ to vanish on $R_j$.
Thus we need to extend a correction from $(S_j)_1$ into $(R_i)_\infty$.
This is the first extension in Theorem~\ref{in:ac}.

Using the normalized pairings, define the desired restriction $p$
of $\Xi^*$ to $(S_j)_1$ by
\[
       \langle p(y),z\rangle_{N_i}
           =\langle I_j^*y, \Phi C_i z\rangle,\qquad z\in L_1^{N_i}.
\]
The map $p$ takes values in $L_\infty^{N_i}$, has norm at most $1/\kappa$ and kills
$R_j$. For $y\in S_j$ and $v\in V_i$, we have
\[
 \langle p(y),v\rangle_{N_i}
   =\langle I_j^*y,\Phi A_iv\rangle
   =\langle I_j^*y,I_j^*YA_iv\rangle
   =\langle y,YA_i v\rangle_{N_j}.
\]
Here $C_i v=A_i v$, and only the common $H_j$ component of
$S_j$ and $V_j$ contributes to the last pairing.

We now construct the unrestricted extension through its adjoint $p_0$.
For each $y=N_j e_t$ in the normalized coordinate basis of $L_1^{N_j}$ extend the
functional $v\mapsto\langle y,YA_i v\rangle_{N_j}$ on $(V_i)_1$ by Hahn--Banach with
norm at most $\tau b$. The representing vectors define $p_0:L_1^{N_j}\to
L_\infty^{N_i}$ by linearity with $\norm{p_0}\le\tau b$. By construction $p_0$ has
the required pairing on $V_i$ for every $y$. The difference $p-p_0|_{S_j}$
annihilates $V_i$ in its output, hence has range in $R_i$. The first extension in
Theorem~\ref{in:ac} gives an extension $p_1$ of the difference with range in
$(R_i)_\infty$ and norm at most $M(1/\kappa+\tau b)$. Therefore
\[
              \norm{p_0+p_1}\le M/\kappa+(1+M)\tau b\le b.
\]
The last inequality follows from \eqref{eq:small} and
$b\ge 2M/\kappa$. The adjoint $\Xi$ of $p_0+p_1$ has range in $V_j$ because this sum
kills $R_j$. Since $p_1$ takes values in $R_i$, testing on $V_i$
gives $\Xi|_{V_i}=YA_i$. Since $p_0+p_1=p$ on $S_j$, testing against
$I_j h$ gives $I_j^*\Xi=\Phi C_i$. This proves \eqref{eq:z}. By the rule
after \eqref{eq:cj}, the new map on the quotient therefore preserves
both the bound and the lift identity, and it agrees with $Y$ on the
preceding space.

\heading{The Euclidean step at stage $n$}
Let $Y$ be the lift on $E_n$. To annihilate
$\Gamma h=\Lambda h+J_n\iota h$, we must assign the value
$-Y\Lambda h$ to $J_n\iota h$. On $(\ran\iota)^\perp$ we are free to
lift $\Phi J_n$ by the ordinary Euclidean construction. Denote
that lift by $\Xi$. Together these choices give the extension
\[
        x+J_n(\iota h+k)\longmapsto Y(x-\Lambda h)+\Xi k,\qquad k\perp\ran \iota .
\]
It lifts $\Phi$ because $\Phi J_n \iota=-\Phi \Lambda$, vanishes on $\ran \Gamma$,
and has norm at most
$b_0+1/\kappa\le b_*$. In fact the norm of the image is bounded by
$b_0\norm x+b_0\norm h+\kappa^{-1}\norm k$, and both $\norm h$ and
$\norm k$ are at most $\norm{\iota h+k}$. This increase occurs just once.

Applying these rules in the order of construction gives
$Y^0=Y_{E^-}$ satisfying \eqref{eq:y}. Every subsequent extension
will preserve these values on $E^-$.

\subsection{The uniform graph estimate}

At occurrence $j$ itself use zero on the new summand. This is consistent because
$Y^0\Gamma=0$. We no longer require the equality with $\Phi$ on new vectors. On later
Euclidean steps use zero again. At every later quotient step $k>j$
the indices are in the order needed for a direct extension.
We extend $YA_k$
from $(V_k)_1$ to $L_1^{N_k}$ with target $(V_j)_\infty$ by the second extension in
Theorem~\ref{in:ac}. Its norm is at most $M\tau b_*\le b_*$. Thus there is a map
$Y_j:X_{\R}\to(V_j)_\infty$ of norm at most $b_*$.
Along the repetitions of our fixed graph map,
\begin{equation}\label{eq:pointwise}
                   I_j^*Y_j x\longrightarrow \Phi x
                     \qquad(x\in X_{\R}).
\end{equation}
Indeed there is eventual equality on every stage $E_m$, and the operators are
uniformly bounded from $X_{\R}$ to $\ell_2^d$, since $\norm{I_j^* y}_2\le\norm
y_2\le\norm y_\infty$.

Compute the trace of $Y_jTC_j$ on $\R^{N_j}$. In the coordinate basis its modulus is
at most $b_*\norm T$, since each $\norm{C_j e_t}\le1/N_j$. In a basis adapted to
$W_j,H_j,R_j$ only the $H_j$ block contributes, by \eqref{eq:cj} and $\ran
Y_j\subset V_j$. Hence
\[
          \tr(Y_jTC_j)=\eta\,\tr(I_j^*Y_j T \Gamma).
\]
As in \cite[proof of Lemma~3.3(i)]{Acu}, the $d$ vectors
$T\Gamma e_a$ are fixed along repetitions. Indeed
$C_j I_j e_a=\eta\Gamma e_a$ at every occurrence, even though the
ambient dimension $N_j$ changes. Thus the difference between
$\tr(I_j^*Y_j T\Gamma)$ and $\tr(\Phi T\Gamma)$ has modulus at most
\[
          \sum_{a=1}^d\norm{(I_j^*Y_j-\Phi)T\Gamma e_a}_2
                         \longrightarrow 0
\]
by \eqref{eq:pointwise}. We need no convergence in operator norm.
This proves $|\tr(\Phi T\Gamma)|\le K\norm T$ with $K=b_*/\eta$.

Now $\tr(\Phi T\Gamma)=\sum_a f_a(T\Gamma e_a)$. Taking the supremum over the
allowed $\Phi$ gives the norm in the finite $\ell_2$-sum of copies
of $X_{\R}/\ran \Gamma$, since the dual of this quotient is the
annihilator of $\ran \Gamma$. Indeed, write
$r_a=\dist(T\Gamma e_a,\ran\Gamma)$ and $r=(\sum_a r_a^2)^{1/2}$.
Cauchy--Schwarz bounds the trace in modulus by $r$. If $r>0$,
for each $r_a>0$ choose by Hahn--Banach a functional of norm one
on the quotient taking the value $r_a$ at the $a$th coset. Pull it back and multiply it by
$r_a/r$ to obtain $f_a$, using $f_a=0$ for the remaining indices.
Then $\sum_a\norm{f_a}^2=1$ and the trace equals $r$. Thus, as in
\cite[Corollary~3.4]{Acu},
\begin{equation}\label{eq:distance}
       \left(\sum_{a=1}^d \dist(T\Gamma e_a,\ran \Gamma)^2\right)^{1/2}
                    \le K\norm T .
\end{equation}
This also holds for any pair $(\Lambda,\iota)$ satisfying \eqref{eq:pairs},
including pairs outside the list. Choose listed $\Gamma_l\to \Gamma$ at
this stage with fixed domain, and for each $a$ choose $\Gamma_lh_{l,a}$
nearest to $T\Gamma_le_a$. Such points exist in the finite-dimensional
ranges. By \eqref{eq:graph},
$\norm{h_{l,a}}_2\le\norm{\Gamma_lh_{l,a}}\le2\norm{T\Gamma_le_a}$. Hence
\[
\begin{split}
 \dist(T\Gamma e_a,\ran \Gamma)
 &\le \dist(T\Gamma_le_a,\ran \Gamma_l)\\
 &\quad+\norm{T}\norm{\Gamma-\Gamma_l}+\norm{\Gamma-\Gamma_l}\norm{h_{l,a}}_2 .
\end{split}
\]
The last two terms tend to zero in the finite $\ell_2$-sum over
$a$. This proves \eqref{eq:distance} in the required generality.

\subsection{Determining the scalar before testing the list}

We follow \cite[Lemma~3.5 and Proposition~3.6]{Acu}. Graphs with
$\Lambda=0$ test the action on every subspace of the new Euclidean
summand. Coordinate subspaces will bound the off-diagonal terms.
Sums of pairs will then compare the diagonal terms. Put $m=2n$, $u_i=J_ne_i$ and
$b=K\norm T$. Using $\Lambda=0$ in \eqref{eq:distance}, first with all $m$ coordinates,
choose a real matrix $(a_{ki})$ with
\[
       \left(\sum_i\left\|Tu_i-\sum_k a_{ki}u_k\right\|^2\right)^{1/2}
       \le b,\qquad
       \left\|\sum_k a_{ki}u_k\right\|\le2\norm T
\]
by taking nearest points. For a nonempty subset $S$ of the coordinates, test the
corresponding coordinate subspace in \eqref{eq:distance}. Its distances from $Tu_i$,
$i\in S$, have $\ell_2$ norm at most $b$. Replacing $Tu_i$ by the nearest points
just chosen costs at most another $b$. Hence
\[
            \sum_{i\in S,\ k\notin S}|a_{ki}|^2\le4b^2 .
\]
Here the distance of a vector of $J_n H^{(n)}$ to a coordinate subspace is
Euclidean. The estimate also holds for the empty set. Summing
over singletons would give $4mb^2$. Instead, put each coordinate
in $S$ independently with probability $1/2$. Each ordered pair
$i\ne k$ occurs with $i\in S$ and $k\notin S$ with probability
$1/4$. Taking expectations therefore bounds the sum of all
off-diagonal squares by $16b^2$. With $a_i=a_{ii}$ we have
$\big(\sum_i\norm{Tu_i-a_i u_i}^2\big)^{1/2}\le5b$.

Every diagonal matrix preserves all coordinate subspaces.
To distinguish a diagonal matrix from a scalar, take a line
spanned by $e_i+e_k$. We can test $m/2$ such lines at once by
partitioning the coordinates into pairs $\{i,k\}$ and using the
orthonormal list $(e_i+e_k)/\sqrt2$. The distance of $(a_i u_i+a_k u_k)/\sqrt2$ to the span of the
corresponding pair sums is $|a_i-a_k|/2$. The paired errors have $\ell_2$ norm at
most $5b$ by the triangle inequality and $(r_1+r_2)^2/2\le r_1^2+r_2^2$. Thus
\eqref{eq:distance} gives $\sum_{\rm pairs}|a_i-a_k|^2\le144b^2$. Each pair appears
with probability $1/(m-1)$ in a uniform matching. For $\mu_n=m^{-1}\sum_i a_i$ this
yields
\[
 \sum_i|a_i-\mu_n|^2=\frac1m\sum_{i<k}|a_i-a_k|^2\le144b^2.
\]
Since $|a_i|\le\norm{\sum_k a_{ki}u_k}\le2\norm T$, the same
bound holds for $|\mu_n|$. The off-diagonal estimate and the
last display give $5b+12b=17b$ by the triangle inequality. Thus
\begin{equation}\label{eq:scalar}
        |\mu_n|\le2\norm T,\qquad
        \left(\sum_{i=1}^{2n}\norm{(T-\mu_n I)u_i}^2\right)^{1/2}
                 \le17b .
\end{equation}

The scalar $\mu_n$ has been chosen using only the new Euclidean
summand. We can now test any contraction
$\Lambda:\ell_2^d\to E_n\cap\ker q_{\R}$ with $d\le n$. How can the distance to a graph
control the norm of a vector? Every vector on the graph has
distance zero, however large its norm. We therefore keep $\Lambda$
fixed and vary $\iota$. If the two isometries have orthogonal
ranges, a vector close to both graphs must itself be small.

Take the two disjoint coordinate embeddings $\iota_1,\iota_2$ into the first and last $d$
coordinates of $H^{(n)}$. Set $\Gamma^{(s)}=\Lambda+J_n\iota_s$ and $\mathcal
M_s=\ran \Gamma^{(s)}$ for $s=1,2$. For
$x_i=(T-\mu_n I)\Lambda e_i$, equations \eqref{eq:distance} and \eqref{eq:scalar} give
\[
        \left(\sum_{i=1}^d\dist(x_i,\mathcal M_s)^2\right)^{1/2}\le18b .
\]
Indeed
\[
   x_i=T\Gamma^{(s)}e_i-\mu_n\Gamma^{(s)}e_i
                            -(T-\mu_n I)J_n\iota_se_i .
\]
The middle term lies in $\mathcal M_s$. The first contributes at
most $b$ to the $\ell_2$ norm of the distances and the last at most
$17b$. For $z_s=\Gamma^{(s)}h_s$, the two Euclidean components are
orthogonal. Using the $\ell_1$-sum at stage $n$ and \eqref{eq:graph},
we get
\[
 \norm{z_1-z_2}\ge\norm{\iota_1 h_1-\iota_2 h_2}_2
  =\big(\norm{h_1}^2+\norm{h_2}^2\big)^{1/2}\ge \norm{z_1}/2 .
\]
It follows that
\[
 \norm x\le\norm{x-z_1}+2\norm{z_1-z_2}
          \le3\norm{x-z_1}+2\norm{x-z_2}.
\]
Taking infima gives $\norm x\le3\dist(x,\mathcal M_1)+2\dist(x,\mathcal M_2)$. We conclude that
\begin{equation}\label{eq:alllists}
             \left(\sum_{i=1}^d\norm{(T-\mu_n I)\Lambda e_i}^2\right)^{1/2}
                    \le90b .
\end{equation}

The same $\mu_n$ works for every such $\Lambda$. In fact the entire
sequence of scalars converges. If $l>n$, the first $n$ vectors
$u_i$ of the stage $n$ summand belong to $E_l\cap\ker q_{\R}$ and
give an isometry from $\ell_2^n$. Apply \eqref{eq:alllists} at
stage $l$ to this isometry and compare with \eqref{eq:scalar} at
stage $n$. We obtain
\[
                  \sqrt n\,|\mu_l-\mu_n|\le(90+17)b .
\]
Thus $\mu_n\to\mu$ for a single scalar $\mu$.

For each contraction $\Lambda$ whose finitely many columns lie in the
union in \eqref{eq:denseker}, estimate \eqref{eq:alllists} holds
at every sufficiently late stage. Passing to the limit gives it
with $\mu$. For an arbitrary contraction into the kernel, approximate
its columns by vectors in that union. The maps $\Lambda_r$ so obtained
converge in norm because the domain is finite dimensional. Replacing
$\Lambda_r$ by $\Lambda_r/\max(1,\norm{\Lambda_r})$ preserves this convergence.
Finally the weak $\ell_2$ norm of a tuple is the norm of the map
with those columns, as is seen by taking its adjoint. We have proved
\begin{equation}\label{eq:realone}
       |\mu|\le2\norm T,\qquad
       \pi_2((T-\mu I)|_{\ker q_{\R}})\le90K\norm T .
\end{equation}

\section{Maps from Hilbert space into the quotient construction}\label{sec:lift}

Let $D:\G_{\R}\to X_{\R}$ be a bounded linear map from a separable real Hilbert
space. For $x_i=Dz_i$, Cauchy--Schwarz and orthogonality of the
signs give
\[
 \E\norm{\sum_i\epsilon_i x_i}
 \le\norm D\left(\sum_i\norm{z_i}^2\right)^{1/2}.
\]
Can we retain this bound, up to a fixed factor, as we lift the
sum back through all the quotient steps? We follow
\cite[Lemmas~9.1 and 3.4]{AC}, checking the effect of the added
Euclidean summands and the repeated graphs.

\subsection{Lifting a finite sum of signs}

Form the $\ell_1$-sum of the initial $E_1$, all the added Euclidean summands and the
spaces $L_1^{N_j}$ before quotienting. Its canonical contraction $\mathcal P$ into
$X_{\R}$ is given by the inclusions and the $C_j$. Only the $E_1$ coordinate
contributes to $q_{\R}\mathcal P$. If a family of lifts has initial
coordinates $(h_i',a_i)$, then
\[
                 q_{\R}x_i=Bh_i'+sa_i .
\]
A bound for the expected norm of a lift through $\mathcal P$
controls both initial coordinates. In particular it puts the
sum over $\nu$ in the order required by the Bessel estimate in
Section~\ref{ss:initial}.

For any finite family $x_i$ in a common stage we can lift its sign sum through the
corresponding part of $\mathcal P$ at cost at most $C_*=2C_L$ in expectation, with an
arbitrarily small additive error. More precisely the infimum of
$\E\norm{\sum_i\epsilon_i \widetilde x_i}$ over lifts $\widetilde x_i$
of the coefficients is at most
$C_*\E\norm{\sum_i\epsilon_i x_i}$. This holds initially and is preserved by a
Euclidean step because the two summand norms add pointwise.

If the lifting constant multiplied at each quotient, the bound
could grow with the number of steps. Instead we shall use
Theorem~\ref{in:pi} only on the newest coordinate. The error sent
back to the preceding space then passes through $A_j$, whose norm
we made small in \eqref{eq:small}.

At quotient step $j$ let $\delta>0$. Using \eqref{eq:quot}, choose representatives
for $x=\sum_i\epsilon_i x_i$ on the finite sign cube, writing
\[
       x=v+C_j y,\qquad \E(\norm v+\norm y_1)\le\E\norm x+\delta .
\]
The vectors $v$ and $y$ depend on the signs and need not be sign sums. However,
the image of $y$ under $p:L_1^{N_j}\to L_1^{N_j}/V_j$ is a sign sum, since
$[v,y]\mapsto py$ is a bounded linear map. Theorem~\ref{in:pi} gives a sign
sum $y'$ lifting it with $\E\norm{y'}_1\le C_L\E\norm y_1$. Here the quotient norm
of $py$ is at most $\norm y_1$ pointwise. Hence $y-y'\in V_j$ pointwise, and
\[
                 x-C_j y'=v+A_j(y-y')
\]
is a sign sum taking values in the earlier space. Its coefficients belong to
that space by averaging against the individual signs. In particular,
\[
 \E\norm{x-C_jy'}\le \E\norm v+\tau(1+C_L)\E\norm y_1 .
\]
Lifting this difference in the preceding space costs at most
$C_*$ times the right side in the infimum. Adding the cost of
$y'$ in the new coordinate gives an infimum at most
\[
 C_*\,\E\norm v+
     \big[C_*\tau(1+C_L)+C_L\big]\E\norm y_1
            \le C_*(\E\norm x+\delta)
\]
by \eqref{eq:small}. This completes the induction since $\delta$ was arbitrary.

For the completion, let $x=\sum_i\epsilon_i x_i$. If
$\E\norm x=0$ then all the coefficients vanish. Otherwise, by
density, choose increasing indices $n_l$ and sums $x^{(l)}$ on
the same sign cube with coefficients in $E_{n_l}$ satisfying
$\E\norm{x-x^{(l)}}\le2^{-l}\E\norm x$ for $l\ge1$. With $x^{(0)}=0$
we have
\[
          \sum_{l\ge1}\E\norm{x^{(l)}-x^{(l-1)}}\le3\E\norm x .
\]
Lift each difference at cost at most $2C_*$ times its expected norm,
taking the zero lift for a zero difference. The lifts are summable
in the space of integrable functions on the sign cube with values
in the original $\ell_1$-sum. Their coefficients are summable too,
since $\norm{\E(\epsilon_i z)}\le\E\norm z$. Continuity of $\mathcal P$
shows that their sum lifts the required coefficients. Its expected
norm is at most $6C_*\E\norm x$.

Retain only the initial coordinates $(h_i',a_i)$ of these lifts.
Apply the moment estimate of Section~\ref{ss:initial} to the
Hilbert coordinate and to each scalar coordinate of $\ell_1$.
The two expected norms add to the expected norm in $E_1$,
which is at most the expected norm of the full lift. We obtain
\begin{equation}\label{eq:sign}
\begin{gathered}
 q_{\R}x_i=Bh_i'+sa_i,\\
 \left(\sum_i\norm{h_i'}^2\right)^{1/2}
       +\sum_\nu\left(\sum_i|a_i(\nu)|^2\right)^{1/2}
                 \le C_{\mathrm{sign}}\,\E\norm{\sum_i\epsilon_i x_i},
\end{gathered}
\end{equation}
with $C_{\mathrm{sign}}=6\sqrt3 C_*$.

\subsection{From sign sums to a Hilbert--Schmidt remainder}

Put $D_q=q_{\R}D$. For $x_i=Dz_i$ we might try to set
$Wz_i=h_i'$ and $Sz_i=sa_i$ in \eqref{eq:sign}. But the lifts
can depend on the whole list. We have no assurance that they
respect linear relations among the $z_i$, or even that they
agree when two lists share a vector.

We therefore seek an inequality involving only $D_q$ and $B$.
Suppose for a moment that we already had $D_q=BW+S$ on the
whole domain. Applying its adjoint to $u$ gives
\[
 \norm{D_q^*u}^2\le 2\norm W^2\norm{B^*u}^2+2\norm{S^*u}^2 .
\]
If $S$ is Hilbert--Schmidt, the last term sums to at most
$2\norm S_{\HS}^2$ on \emph{every} finite orthonormal list. This
suggests subtracting a multiple of $BB^*$ from $D_qD_q^*$ and
bounding the trace of the positive part of the difference.
Its square root would then be Hilbert--Schmidt.

To recover the square $\norm{D_q^*u}^2$ from \eqref{eq:sign}, write it as
$\langle q_{\R}D(D_q^*u),u\rangle$. Accordingly, for
any finite orthonormal list $u_i$ in $H_{\R}$, set $z_i=D_q^*u_i$ and
$\chi^2=\sum_i\norm{z_i}^2$ with $\chi\ge0$. Apply \eqref{eq:sign} to $x_i=D z_i$.
The right side is at
most $C_{\mathrm{sign}}\norm D\,\chi$. Now
\[
 \chi^2=\sum_i\langle D_q z_i,u_i\rangle
     =\sum_i\langle h_i',B^*u_i\rangle+\sum_i\langle sa_i,u_i\rangle .
\]
Cauchy--Schwarz bounds the first sum in modulus by
$(\sum_i\norm{h_i'}^2)^{1/2}(\sum_i\norm{B^*u_i}^2)^{1/2}$.
The Bessel estimate of Section~\ref{ss:initial} bounds the
second by $\sum_\nu(\sum_i|a_i(\nu)|^2)^{1/2}$ in modulus.
Thus \eqref{eq:sign} gives
\[
 \chi^2\le C_{\mathrm{sign}}\norm D\,\chi
           \left(1+\left(\sum_i\norm{B^*u_i}^2\right)^{1/2}\right).
\]
After division when $\chi>0$ we square and use $(1+s)^2\le2(1+s^2)$. We obtain for
$a_D=2C_{\mathrm{sign}}^2\norm D^2$ and $Y=D_qD_q^*-a_D BB^*$
the estimate $\sum_i\langle Yu_i,u_i\rangle\le a_D$. This also holds if $\chi=0$.

Let $Y_+$ be the operator obtained from $Y$ by the function
$t\mapsto\max(t,0)$ in the spectral theorem. On the positive
spectral subspace $\mathbf 1_{(0,\infty)}(Y)H_{\R}$ we have $Y=Y_+$. For each initial segment of an orthonormal basis there,
\[
      \sum_{i=1}^m\norm{Y_+^{1/2}u_i}^2
            =\sum_{i=1}^m\langle Yu_i,u_i\rangle\le a_D .
\]
On the orthogonal complement $Y_+^{1/2}$ vanishes. It follows that
$\norm{Y_+^{1/2}}_{\HS}^2=\tr Y_+\le a_D$. This works without an
eigenbasis for $Y$.

It remains to extract the two factors. For a row operator
$(C_1,C_2)$ the product with its adjoint is
$C_1C_1^*+C_2C_2^*$. We therefore write
\[
       D_qD_q^*\le a_D BB^*+Y_+=\Omega\Omega^*,\qquad \Omega=(\sqrt{a_D}\, B,Y_+^{1/2}).
\]
This is precisely $\norm{D_q^*u}\le\norm{\Omega^*u}$ for all $u$.
Hence $\Omega^*u\mapsto D_q^*u$ is well defined and contractive.
Extend it by continuity to $\overline{\ran\Omega^*}$ and by zero
on the orthogonal complement. Denote the adjoint of this extension
by $\Delta=(\Delta_1,\Delta_2)^{\mathsf t}:\G_{\R}\to H_{\R}\oplus_2 H_{\R}$.
Since $\Delta^*\Omega^*=D_q^*$, we obtain
\[
       q_{\R}D=\Omega\Delta=B(\sqrt{a_D}\, \Delta_1)+Y_+^{1/2}\Delta_2 .
\]
Since $\norm{\Delta_i}\le1$, we have
$\norm{\sqrt{a_D}\,\Delta_1}+\norm{Y_+^{1/2}\Delta_2}_{\HS}\le2\sqrt{a_D}$.
This proves \eqref{eq:hs} over the reals.

In Section~\ref{sec:graph} we obtained one scalar by comparing
$\mu_n$ with every later $\mu_l$ on the same $n$ vectors. Here we obtained one pair
of operators by eliminating the choices of lifts. What survived
was a bound on $\sum_i\langle Yu_i,u_i\rangle$ for every finite
orthonormal list. Restricting those lists to the positive spectral
subspace gave exactly the trace bound needed for the remainder.

\section{Passing to complex scalars}\label{sec:complex}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:space}]
Recall from Definition~\ref{def:space} that on $X=X_{\R}+iX_{\R}$ we use
\[
       \norm{x+iy}_X=\sup_{\phi\in\R}
                        \norm{x\cos\phi-y\sin\phi}_{X_{\R}} .
\]
Multiplication by a unimodular scalar changes only the phase in this supremum. The
norm lies between $\max(\norm x,\norm y)$ and $\norm x+\norm y$.
We use the supremum over phases to preserve the norms of real
functionals under complex linear extension. Indeed, if $f$ is real,
\[
 |f(x)+if(y)|=\sup_\phi |f(x\cos\phi-y\sin\phi)|
               \le\norm f\norm{x+iy}_X ,
\]
and restriction to the real space gives the reverse norm inequality.
Use the usual
complex Hilbert norm on $H=H_{\R}+iH_{\R}$. The complex extensions $q,U$ of
$q_{\R},U_{\R}$ are bounded, $q$ is onto by lifting both parts, and
$\norm{Uh}\ge\norm h/\sqrt2$ since the larger of the norms
of the two real components of $h$ is at least $\norm h/\sqrt2$
and $U_{\R}$ is an isometry. Also $qU=B$ and $\ker q=(\ker q_{\R})+i(\ker q_{\R})$.

For a complex endomorphism $F$ write $Fx=F_1x+iF_2x$ for real $x$. Both real maps
have norm at most $\norm F$. Apply \eqref{eq:realone} to them and combine the
scalars as $\mu=\mu_1+i\mu_2$. To see the summing estimate, let $x_j+iy_j$ be a
finite tuple in $\ker q$. The real weak $\ell_2$ norm of either tuple of parts is at
most the complex weak $\ell_2$ norm of the original tuple. Indeed for a real functional $f$ of norm one on the real kernel
we have $\sum_j|f(x_j)|^2\le\sum_j|f(x_j)+if(y_j)|^2$, and
the same holds for the imaginary parts. The norm computation above
applies on the kernel as well. Write $\widetilde F_i=F_i-\mu_i I$. Then
\[
 (F-\mu I)(x_j+iy_j)
          =\widetilde F_1 x_j-\widetilde F_2 y_j+i(\widetilde F_2 x_j+\widetilde F_1 y_j).
\]
The triangle inequality in the $\ell_2$-sum and \eqref{eq:realone}
give \eqref{eq:all}, with a factor at most four in the real bound.

Finally, for $D:\G\to X$ let $\G_{\R}$ be the closed real span of
an orthonormal basis of $\G$. On this real form take the two real
components of $D$, apply the real version of \eqref{eq:hs} to each
and extend the resulting Hilbert space maps complex linearly. For
each such map $C$ the extension satisfies
$\norm{C_{\C}(x+iy)}^2=\norm{Cx}^2+\norm{Cy}^2$, so the operator
norm is unchanged. The same orthonormal basis computes both
Hilbert--Schmidt norms. If the two decompositions are $BW_i+S_i$, then
$qD=B(W_1+iW_2)+(S_1+iS_2)$, using the complex extensions.
The two bounds add, which proves \eqref{eq:hs}. One constant $C_X$
now suffices for both estimates. This proves Proposition~\ref{prop:space}
and completes the proof of Theorem~\ref{th:main}.
\end{proof}

For the compact $B$ of Section~\ref{sec:model}, we can now return
to the role of $\ell_1$ in Section~\ref{ss:initial}.
Every vector of $H$ still has a lift in the initial space, while
\eqref{eq:hs} makes $qD$ compact for every bounded $D:H\to X$.
In particular $qD$ can never equal $I$. The individual lifts
survive all the enlargements without giving a bounded linear
right inverse of $q$.

\needspace{10\baselineskip}
\section{What the three conditions detect on this space}\label{sec:boundary}

The operator $I+Q$ has spectrum $\{1\}$, yet it lies at positive
distance from the hypercyclic operators. How much more can the three
spectral tests detect on this space? In Section~\ref{sec:main} we used
the compactness of $(T-\lambda(T)I)^2$. Proposition~\ref{prop:scalar}
gives the stronger conclusion that
$(T-\lambda(T)I)(S-\lambda(S)I)$ is compact for every pair $T,S$.
In the Calkin algebra this says that
\[
       \B(X)/\mathcal K(X)=\C 1\oplus\mathcal N,\qquad
       \mathcal N^2=\{0\},\quad\mathcal N\ne\{0\}.
\]
Here $\mathcal N$ is the kernel of the induced character. The character
vanishes on compact operators by uniqueness, and
\eqref{eq:cross} gives the zero product. The class of $Q$ is a
nonzero element of $\mathcal N$.

\begin{prop}\label{prop:classification}
On the space $X$ of Theorem~\ref{th:main}, an operator $T$ satisfies
\eqref{eq:h} if and only if $\sigma(T)=\{\lambda\}$ for some
$\lambda\in\T$.
\end{prop}

\begin{proof}
Let $\lambda=\lambda(T)$ and $A=T-\lambda I$. By \eqref{eq:weyl},
connectedness of $\sigma_W(T)\cup\T$ is equivalent to
$|\lambda|=1$. Suppose $z\in\sigma(T)$ and $z\ne\lambda$.
Then $w=(z-\lambda)^2$ is a nonzero spectral point of the
compact operator $A^2$. Its Riesz projection has finite rank
and commutes with $T$. On the complementary subspace $A^2-wI$
is invertible. The commuting factorization
\[
           A^2-wI=(T-zI)(T-(2\lambda-z)I)
\]
makes $T-zI$ invertible there. Indeed, on this subspace its inverse
is $(T-(2\lambda-z)I)(A^2-wI)^{-1}$, since the two factors commute.
Thus $z$ belongs only to the
finite-dimensional part of the spectrum, is isolated and lies in
$\sigma_0(T)$. This proves the forward implication.

Conversely, suppose $\sigma(T)=\{\lambda\}$ with $|\lambda|=1$.
The Riesz projection at $\lambda$ is $I$. It remains to consider
the semi-Fredholm condition at $\lambda$. If $A$ had closed range
and finite-dimensional kernel, it would be bounded below on a
closed finite-codimensional complement $Y$ of that kernel.
For $x\in Y\cap A^{-1}Y$ the same lower bound applies first to $x$
and then to $Ax$. Thus $\norm{A^2x}\ge c^2\norm x$ if
$\norm{Ay}\ge c\norm y$ on $Y$ with $c>0$. The intersection still
has finite codimension, since $A^{-1}Y$ is the kernel of the map
$x\mapsto Ax+Y$ into $X/Y$. A compact operator cannot be bounded
below on this infinite-dimensional subspace.
If $A$ had closed range of finite codimension, the closed range
theorem would give the preceding contradiction for $A^*$, whose
square is compact too. All other translates are invertible.
\end{proof}

The argument excluding semi-Fredholmness at
$\lambda$ used only compactness of $(T-\lambda I)^2$. At every other
point the index is zero by \eqref{eq:weyl}. Thus every operator on
$X$ passes the index test. Connectedness asks whether $|\lambda|=1$,
and $\sigma_0(T)=\varnothing$ excludes every spectral point other than $\lambda$.
\subsection*{A single pair of open balls}
Write $\mathcal U,\eps,c_0$ as in Theorem~\ref{th:main}, let
$\norm{T-T_0}<\eps$, and set $\lambda=\lambda(T)$. Let $\mathcal V$ be the open ball
of radius $c_0$ about zero. Suppose
we ask only for one visit from $\mathcal U$ to $\mathcal V$, and
allow the nearby operator to depend on this pair of balls. If it
satisfies even the connectedness condition in \eqref{eq:h}, then
\eqref{eq:weyl} forces $|\lambda|=1$. Consequently
\[
               T^n\mathcal U\cap\mathcal V=\varnothing
                    \qquad(n\ge1)
\]
by \eqref{eq:uniform}. In particular the same conclusion holds for
$T=I+Q+F$ when $\norm F<\eps$ and $\sigma(Q+F)=\{0\}$, since
$\lambda\in\sigma(T)$ then gives $\lambda=1$. Without any spectral
restriction on the perturbation, Section~\ref{sec:main} excludes
hypercyclicity throughout the neighbourhood.

The choice of $1$ on $\T$ is immaterial. If $\theta\in\T$ and
$\norm{T-\theta T_0}<\eps$, apply Theorem~\ref{th:main} to
$\theta^{-1}T$. If its scalar is $\lambda$, then
$(T-\theta\lambda I)^2$ is compact and
$\norm{T^nx}=\norm{(\theta^{-1}T)^nx}$. The last argument of
Section~\ref{sec:main} therefore applies directly to $T$, with
scalar $\theta\lambda$ and the same balls.

\subsection*{The generalized kernel and the geometry of the example}
Since $Q^k=UJ^{k-1}Lq$ and $U,J,L$ are injective, we have
$\bigcup_{k\ge1}\ker Q^k=\ker q$, a proper closed subspace.
In fact no $S$ with $\norm{S-Q}<\eps$ has dense generalized kernel.
Otherwise \cite[Theorem~3.1]{Bo} would put $I+S$ in
$\overline{\HC(X)}$, which is disjoint from the open
$\eps$-ball about $T_0$.

The size of a projection onto a finite-dimensional subspace of
$\ker q$ must grow with the dimension. In fact, let $P$ be a projection
on $X$ of rank $n\ge1$ with range in $\ker q$. Since $P$ is compact,
$\mu_P=0$. Applying \eqref{eq:domination} to $P/\norm P$ and
restricting to $\ran P$ gives an evaluation map $J_\nu$ with
$\norm{x}\le C_X\norm P\norm{J_\nu x}$ there. Choose $x_i\in\ran P$
so that $(J_\nu x_i)_{i=1}^n$ is an orthonormal basis of its image.
For $\norm f\le1$ the functional $fJ_\nu^{-1}$ on that image has
norm at most $C_X\norm P$. Consequently
\[
      n=\int\sum_{i=1}^n |f(x_i)|^2\,\dd\nu(f)
           \le C_X^2\norm P^2 .
\]
Thus $\norm P\ge\sqrt n/C_X$.

For instance, when $H^{(n)}$ was adjoined to $E_n$, the projection
onto the new summand had norm one. It still has norm one on the
complexification of that sum, by taking the supremum over phases as in
Section~\ref{sec:complex}. But its range is a complex subspace of
$\ker q$ of dimension $2n$. Every projection from $X$ onto this same
subspace has norm at least $\sqrt{2n}/C_X$.

The initial summands survive all the isometric inclusions. After
complexification $X$ contains copies of $\ell_1$ and $\ell_2$, since
the norm in Section~\ref{sec:complex} is equivalent on each summand
to its usual complex norm. This places $X$ outside the class in
\cite[Theorem~1.1]{Go}. Indeed, a countable $\ell^p$-sum of
finite-dimensional spaces for $1<p<\infty$ is reflexive, and a
countable $c_0$-sum of such spaces has separable dual. Neither can contain $\ell_1$.
An $\ell_1$-sum of finite-dimensional spaces has the Schur property,
so it cannot contain $\ell_2$.
For the last assertion, a weakly null sequence tends to zero on
every finite set of coordinates. If its norms stay above some
$\delta>0$ along a subsequence, successive truncations give a
further subsequence within $\delta/4$ of vectors on disjoint finite
intervals. Combining norming functionals on those intervals gives
one functional of norm at most one whose real parts on the
subsequence are at least $\delta/2$, a contradiction.

\needspace{13\baselineskip}
There are two distinct limitations here. A reflexive example would
have to dispense with the copy of $\ell_1$ that supplied the
individual lifts and the coordinate estimate in
Section~\ref{ss:initial}. Replacing it by a Hilbert summand mapped identically
onto the quotient would restore surjectivity but violate
\eqref{eq:hs} for compact $B$.

For compactness of $Q$ the difficulty lies elsewhere. As long as
$q$ is onto, $L$ is unitary and $U$ is bounded below, $ULq$ has
closed infinite-dimensional range $UH$. Changing the order of
fractional integration alone cannot make this product compact.
We therefore leave the following two questions open.

\begin{question}\label{qu:reflexive}
On a separable infinite-dimensional reflexive complex Banach space,
do the three conditions in \eqref{eq:h} suffice for approximation
in norm by hypercyclic operators?
\end{question}

\begin{question}\label{qu:compact}
If $K$ is a compact quasinilpotent on a separable infinite-dimensional
complex Banach space $X$, must $I+K$ belong to $\overline{\HC(X)}$?
\end{question}

\clearpage
\appendix
\section{The random subspace extension estimate}\label{app:extension}

We prove the estimate of Aznay and Chabbabi used in
Theorem~\ref{in:ac}. The proof follows \cite[Section~6]{AC}. We work
directly with matrices and use a trial subspace to estimate a Gaussian
conditional expectation. This keeps the normalization of both the
extension and the probability bound visible.

All spaces in this appendix are real. Matrix letters and dimensions
are local to the appendix. In particular, $X$ denotes a matrix,
$V$ and $W$ are subspaces of the column and row coordinate spaces,
and $E$ will denote an error matrix.
We write $|x|_{p,n}$ for the
norm of $x$ in $L_p^n$ with uniform probability measure. A uniform
$k$-plane has the rotation-invariant distribution on the
$k$-dimensional subspaces. Equivalently, it is the span of $k$
independent standard Gaussian vectors, which are linearly independent
almost surely. We write $P_V$ for orthogonal projection onto $V$.

\begin{theorem}[Aznay and Chabbabi {\cite[Theorem~6.1(ii) and Lemma~6.3(i)]{AC}}]\label{th:random}
There is a numerical $\kappa>0$ with the following property.
Fix $0<c\le1$, a positive integer $m$ and a subspace $W\subset\R^m$
such that $|w|_{1,m}\ge c|w|_{2,m}$ on $W$. Let $V$ be a uniform
$k$-plane in $\R^n$, where $n/3\le k\le3n/5$.
With probability tending to one as $n\to\infty$, both of the
following assertions hold.
\begin{enumerate}
\item $|v|_{1,n}\ge\kappa|v|_{2,n}$ for every $v\in V$.
\item Every linear map $A:V_1\to(W^\perp)_\infty$ extends to a linear map
$L_1^n\to(W^\perp)_\infty$ of norm at most $M(c)\norm A$.
\end{enumerate}
The constant $M(c)$ depends only on $c$.
\end{theorem}

\subsection{A reformulation by distances}
The first assertion is a form of Kashin's norm comparison
\cite[p.~332, final assertion]{Ka}.
Here a direct volume estimate suffices. For a uniform point $u$ on
the $L_2^n$ unit sphere, the cone from the origin to the part where
$|u|_{1,n}\le s$ lies in the $L_1^n$ ball of radius $s$. The cone
occupies the same fraction of the Euclidean ball as its base does of
the sphere. The Euclidean ball contains $[-1,1]^n$. Consequently
\[
 \mathbb P\{|u|_{1,n}\le s\}
 \le\frac{(2ns)^n}{n!\,2^n}\le (es)^n.
\]
A maximal $\kappa$-separated set of the Euclidean unit sphere in
$\R^k$ has at most $(3/\kappa)^k$ points by packing disjoint balls
of radius $\kappa/2$, and it is a $\kappa$-net. Map this net by a
uniform isometry into $L_2^n$ with range $V$. Since
$|\cdot|_{1,n}\le|\cdot|_{2,n}$, failure of the comparison on $V$
forces some image point to have $L_1^n$ norm at most $2\kappa$.
The exceptional probability is bounded by
$(2e\,3^{3/5}\kappa^{2/5})^n$, which tends to zero for
$\kappa=10^{-3}$.

For the second assertion, fix $A:V_1\to(W^\perp)_\infty$.
Suppose we extend the $m$ coordinate
functionals of $A$ separately. If $w\in W$, the linear combination
with coefficients $w_i$ vanishes on $V$. It must continue to vanish
on $\R^n$ for the extension to take values in $W^\perp$. We can
impose all these relations in a single application of Hahn--Banach
by testing the $m$ functionals on the columns of an $n$-by-$m$ matrix.
Let
$\mathcal C$ consist of matrices with columns in $V$ and $\mathcal D$
of those with rows in $W$. Write
\[
  |X|_{\rm av,1}=\frac1{nm}\sum_{s,i}|X_{si}|,\qquad
  p(X)=\frac1m\sum_i |X_{\cdot i}|_{2,n}.
\]
Define
\[
              \varphi_A(X)=\frac1m\sum_i (A X_{\cdot i})(i)
                    \qquad (X\in\mathcal C).
\]
The column estimate gives $|\varphi_A(X)|\le\norm A |X|_{\rm av,1}$.
Testing $v e_i^{\mathsf t}$ gives equality of the norms, since both
the value $(Av)(i)$ and the norm $|v|_{1,n}$ acquire the factor $1/m$.
The condition on the range says exactly that
$\varphi_A(vw^{\mathsf t})=m^{-1}w^{\mathsf t}Av=0$ whenever $v\in V$
and $w\in W$. These matrices span $\mathcal C\cap\mathcal D$, as
$X=P_VXP_W$ on the intersection. Conversely, from any functional
$\varphi$ on $\mathcal C$ vanishing on that intersection we recover
such an $A$ by $(Av)(i)=m\varphi(v e_i^{\mathsf t})$.

Every extension with the required range must give the functional
$X+Y\mapsto\varphi_A(X)$ on $\mathcal C+\mathcal D$, with $X\in\mathcal C$
and $Y\in\mathcal D$. Vanishing on the intersection makes this rule
well defined. Hahn--Banach extends it to all matrices with the same
norm. The column formula now gives an extension of $A$ with values
in $W^\perp$, since the extended functional vanishes on $\mathcal D$.

What does the freedom to add $Y$ cost? For $X\in\mathcal C$ write
$a(X)$ and $b(X)$ for its distances in $|\cdot|_{\rm av,1}$ to
$\mathcal C\cap\mathcal D$ and $\mathcal D$, respectively.
The functional has the same value on every representative of a
coset. Taking the smallest norm of a representative in each case gives
\[
 \norm A=\sup_{a(X)\le1}|\varphi_A(X)|,\qquad
 \min_{\widetilde A}\norm{\widetilde A}
       =\sup_{b(X)\le1}|\varphi_A(X)|.
\]
Both suprema are over $X\in\mathcal C$, and the minimum is over all
extensions into $(W^\perp)_\infty$. Thus $a\le M(c)b$ suffices.
Conversely, equip $\mathcal C/(\mathcal C\cap\mathcal D)$ with the
quotient norm induced by $|\cdot|_{\rm av,1}$. For $a(X)>0$ choose
a norming functional for the class of $X$ in this quotient.
Its pullback is some $\varphi_A$ with $\norm A=1$. An extension of
norm at most $M(c)$ gives $a(X)=|\varphi_A(X)|\le M(c)b(X)$.
The case $a(X)=0$ is immediate. Hence the desired estimate is equivalent to
\[
  \min_{Z\in\mathcal C\cap\mathcal D}|X-Z|_{\rm av,1}
       \le M(c)\min_{Y\in\mathcal D}|X-Y|_{\rm av,1}
                    \qquad(X\in\mathcal C).
\]
We now strengthen the left side by measuring each column in the normalized Euclidean
norm, in which orthogonal projections are contractive. We
shall prove the stronger estimate
\begin{equation}\label{minimum}
  \min_{Z\in\mathcal C\cap\mathcal D}p(X-Z)
       \le M(c)\min_{Y\in\mathcal D}|X-Y|_{\rm av,1},
                    \qquad X\in\mathcal C ,
\end{equation}
using $|X|_{\rm av,1}\le p(X)$. This is the matrix form of
\cite[Theorem~6.1(i)]{AC}.

\heading{The cost of projecting every row onto $W$}
The first candidate is $Z=XP_W$. This matrix has rows
in $W$, and its columns are linear combinations of columns of $X$.
For $Y\in\mathcal D$ and $E=X-Y$ we have $X-Z=EP_{W^\perp}$. Thus
by Cauchy--Schwarz and orthogonal projection,
\[
      p(X-Z)\le\rms{X-Z}\le\rms E ,
\]
where $\rms E$ is the square root of the mean squared entry.
The right side of \eqref{minimum} measures the mean absolute entry.

There is a genuine loss here, even if we compute the projected
error exactly. For $m\ge2$ put
$r=\sqrt{m-1}$ and let $W$ be spanned by $w=(r,1,\ldots,1)^{\mathsf t}$.
Here $|w|_{1,m}=(r+r^2)/m\ge1$ and $|w|_{2,m}^2=2r^2/m<2$, so $c=1/\sqrt2$ works
for every $m$. Choose $v\in V$ with $|v|_{2,n}=1$ and set
$X=ve_1^{\mathsf t}$. Every matrix in $\mathcal D$ is of the form
$aw^{\mathsf t}$. The
sum of the column norms of $X-aw^{\mathsf t}$ is
\[
 |v-ra|_{j,n}+r^2|a|_{j,n}
     \ge |v|_{j,n}+(r^2-r)|a|_{j,n}\ge |v|_{j,n}
     \qquad (j=1,2).
\]
Taking $a=0$ therefore attains both minima in \eqref{minimum}. Thus
$b(X)=|v|_{1,n}/m\le 1/m$ and $p(X)=1/m$. Yet $\rms X=1/\sqrt m$ and
\[
           XP_W=\frac{vw^{\mathsf t}}{2r},\qquad
           p(X-XP_W)=\frac{1+r}{2m}.
\]
Indeed, the error has first column $v/2$ and $m-1$ further
columns $-v/(2r)$. The projection has spread the first column over all the others,
at a cost $(1+\sqrt{m-1})/2$ times the minimum of $p(X-Z)$ over $Z\in\mathcal C\cap\mathcal D$. The estimate
in \eqref{minimum} must have a constant independent of $m$.

Can we use orthogonal projection on a large rectangle and pay for
the exceptional columns separately? For any $Y\in\mathcal D$, the
error $E=X-Y$ satisfies
\[
                         P_{V^\perp}EP_{W^\perp}=0 .
\]
Indeed $P_{V^\perp}X=0$ and $YP_{W^\perp}=0$. The same
identity holds on any retained rectangle when $V$ and $W$ are
replaced by their coordinate restrictions. If the mean absolute
entry is small, only a sparse set of entries can be large. We
shall delete a small fraction of the rows and columns to make
this set sparse in each remaining row and column. If the two
projections together retain a definite fraction of the Euclidean
norm of the large entries, the identity bounds that norm in terms
of the small entries. Since the rectangle depends on $E$, the
bound must hold simultaneously for all allowed deletions.

\subsection{A uniform bound for sparse columns}
We use the ordinary Euclidean inner product on matrix entries and
the Frobenius norm $\norm{\cdot}_{\F}$. In this appendix $C$ denotes
a positive numerical constant which can change between estimates.
We indicate dependence on $c$ by $C(c)$.

For a fixed matrix $E$ and a fixed orthogonal projection $P$,
a uniform rank-$k$ projection $\Pi$ preserves on average the fraction
$k/n$ of $\|EP\|_{\F}^2$. Indeed rotation invariance makes $\E\Pi$
a scalar matrix and its trace is $k$. We need an upper bound close
to this average even when we choose the sparse matrix after seeing
$\Pi$. When $\|EP\|_{\F}$ is bounded below by a fixed multiple of
$\|E\|_{\F}$, this will leave a definite fraction for $I-\Pi$. Moreover
the number of possible row deletions grows exponentially in $n$.
For fixed $m$ we therefore seek an exponentially small probability
of failure for each choice of retained coordinates.

\needspace{9\baselineskip}
\begin{lemma}[{\cite[Lemma~6.2]{AC}}]\label{lem:sparse}
Fix an orthogonal projection $P$ on $\R^m$. Let $\Pi$ project onto a uniform
$k$-plane in $\R^n$ and $\alpha=k/n\in[1/3,2/3]$. For each $\xi>0$ there exist
$\delta\in(0,1/4)$ and $b>0$ depending only on $\xi$ such that outside an event of
probability at most $\exp(Cm^2\log(2m)-bn)$,
\begin{equation}\label{sparse}
 \|\Pi E P\|_{\F}^2\le\alpha\|EP\|_{\F}^2+\xi\|E\|_{\F}^2
\end{equation}
simultaneously for all $n$-by-$m$ matrices $E$ with at most $\delta n$ nonzero
entries per column.
\end{lemma}

\begin{proof}
The sparsity hypothesis concerns $E$. Multiplication by $P$ can
spread its supports. Even before multiplication, counting the
supports of size $\lfloor\delta n\rfloor$ independently in the $m$
columns would give $\binom n{\lfloor\delta n\rfloor}^m$ choices.
We want $\delta$ independent of $m$. We shall use the sparsity
directly in a Gaussian estimate and count only a collection of
$m$-by-$m$ matrices whose size is independent of $n$.

By homogeneity take $\norm E_{\F}\le1$. Then the Gram matrix
$E^{\mathsf t}E$ has trace at most one. We could bound all these
Gram matrices by $I$. But with a common upper bound $D$, the
Gaussian estimate below involves a row with covariance $PDP$.
The sum of its coordinate variances is $\tr(PDP)$, which for
$D=I$ is $\operatorname{rank}P$ and can be as large as $m$.
We therefore group the matrices so that each group has a common
upper bound of trace at most two.

Put $A_E=EPE^{\mathsf t}$, so
$\|A_E\|_{\F}\le\tr A_E\le1$. For $D\ge0$ of trace at most two, let $\mathcal E_D$
consist of the above matrices with $E^{\mathsf t}E\le D$. Define
$\phi_D(H)=\sup_{E\in\mathcal E_D}\langle H,A_E\rangle_{\F}$. The difference on the
left of \eqref{sparse} after subtracting its main term is $\langle\Pi-\alpha
I,A_E\rangle_{\F}$. For each group we retain the normalization $\|E\|_{\F}\le1$. The
set $\mathcal E_D$ contains zero and is compact. The function $\phi_D$ is convex,
positively homogeneous and $1$-Lipschitz.

For $E,F\in\mathcal E_D$,
\[
 \|A_E-A_F\|_{\F}\le
 \|(E-F)PE^{\mathsf t}\|_{\F}+\|FP(E-F)^{\mathsf t}\|_{\F}
 \le2\|(E-F)PD^{1/2}\|_{\F}.
\]
Indeed, the square of the first term equals
$\tr((E-F)PE^{\mathsf t}EP(E-F)^{\mathsf t})$, which increases
when $E^{\mathsf t}E$ is replaced by $D$. Transposition gives the
same bound on the second term. There is no need for $D$ to commute with $P$.

\heading{The Gaussian mean}
Let $\mathsf{Z}$ be standard Gaussian in the real symmetric matrices with the Frobenius inner
product and $G$ a standard $n$-by-$m$ Gaussian matrix. The increment comparison of
Sudakov and Fernique, stated as the Slepian--Fernique inequality
in \cite[Theorem~6.8, p.~154]{vH}, gives
\[
 \E\phi_D(\mathsf{Z})\le2\E\sup_{E\in\mathcal E_D}\langle GD^{1/2}P,E\rangle_{\F}.
\]
Indeed $\langle GD^{1/2}P,E\rangle_{\F}=\langle G,EPD^{1/2}\rangle_{\F}$.
The two Gaussian increment variances, including the factor $2$ in
the second process, are the squares of the outside terms of the
preceding estimate. Apply the comparison first to increasing finite
subsets of $\mathcal E_D$ containing zero and having dense union.
By continuity the nonnegative maxima increase to the two suprema,
so monotone convergence gives the displayed inequality.

We can now use the sparsity of $E$ directly.
Put $s=\lfloor\delta n\rfloor$ and let $\|y\|_{[s]}$ be the Euclidean
norm of the $s$ largest absolute coordinates. For a standard Gaussian
vector $g$ in $\R^n$ split each square at $u=2\log(e/\delta)$.
The largest $s$ squares sum to at most $su+\sum_i(g_i^2-u)_+$.
Integrating $\mathbb P\{g_i^2>v\}\le2e^{-v/2}$ gives
\[
 \E\|g\|_{[s]}^2\le su+2n\int_u^\infty e^{-v/2}\,\dd v
                         \le Cn\delta\log(e/\delta).
\]
For $Y=GD^{1/2}P$ the supremum is at most $(\sum_i\|Y_{\cdot i}\|_{[s]}^2)^{1/2}$ by
Cauchy--Schwarz. Column $i$ has law $\sqrt{(PDP)_{ii}}\,g$. Since $\tr(PDP)\le2$, we
have
\begin{equation}\label{mean}
                  \E\phi_D(\mathsf{Z})\le C\sqrt{n\delta\log(e/\delta)} .
\end{equation}
Only the marginal column laws enter this estimate. The supports can depend on the
realized matrix.

\heading{Passing from a Gaussian matrix to a projection}
We need deviations of fixed size for the projection to correspond to
Gaussian deviations of order $\sqrt n$. This would give the exponent
needed for simultaneous deletions. How can we couple the two? A projection
independent of $\mathsf{Z}$ would give $\E(\mathsf{Z}\mid\Pi)=0$. Choosing the
eigenvectors with the largest eigenvalues instead maximizes the
trace of the compression while preserving the uniform law of the plane.

Represent $\mathsf{Z}=(G_0+G_0^{\mathsf t})/2$ with $G_0$ a standard square Gaussian matrix.
The diagonal entries have variance one, and independent upper off-diagonal entries
have variance $1/2$. This is the standard Gaussian for the Frobenius geometry of
symmetric matrices. The spectrum is simple almost surely since its discriminant is a
nonzero polynomial. Let $\mu_1\ge\cdots\ge\mu_n$ be its eigenvalues and let $\Pi$ be
the top $k$ projection.

Conjugation by an independent uniform orthogonal matrix preserves the joint law of
$\mathsf{Z}$ and the ordered eigenvalues. Conditional on any original eigenframe this random
rotation gives the same uniform frame of eigenlines. Thus the rotated eigenlines are
independent of the ordered eigenvalues, and so are the original ones. Given $\Pi$,
permutation symmetry within either group gives conditional means $\Pi/k$ and
$(I-\Pi)/(n-k)$ for its individual line projections. As $\E\tr \mathsf{Z}=0$, writing
$m_k=\E\sum_{i\le k}\mu_i$ gives
\begin{equation}\label{projection}
 \E(\mathsf{Z}\mid\Pi)=\frac{m_k}{k}\Pi-\frac{m_k}{n-k}(I-\Pi)
     =a_{n,k}(\Pi-\alpha I),\qquad a_{n,k}=\frac{m_k}{k(1-\alpha)}.
\end{equation}

To bound $m_k$ from below we only need one trial plane with a large
expected trace. For $k\le n/2$ split the coordinates into groups of
sizes $k,n-k$ and write $\mathsf{Z}$ in blocks with diagonal blocks $\mathsf{Z}_{11},\mathsf{Z}_{22}$
and lower left block $H$. The entries of $H$ are independent
$N(0,1/2)$ variables, independent of the diagonal blocks. We can
therefore choose our plane using $H$ alone and leave the two diagonal
contributions centred. For any $(n-k)$-by-$k$ matrix $Q$ with
orthonormal columns the vectors $(e_i,Qe_i)/\sqrt2$ are orthonormal.
The trace of the compression to their span equals
\[
 \tfrac12\tr \mathsf{Z}_{11}+\tfrac12\tr(Q^{\mathsf t}\mathsf{Z}_{22}Q)
                  +\tr(Q^{\mathsf t}H).
\]
To make the last term positive, apply Gram--Schmidt to the columns of
$H$, writing $H=QR$ with positive diagonal of $R$. The expected trace
is now $\E\tr(Q^{\mathsf t}H)=\sum_i\E R_{ii}$.

Conditional on the preceding columns, $R_{ii}$ is the length of a Gaussian with
variance $1/2$ in $n-k-i+1$ dimensions. Its mean is at least $\sqrt{(n-k-i+1)/\pi}$
by the sum of the absolute coordinates divided by the square root of the dimension.
For $i\le\lceil k/2\rceil$ this dimension is at least $n/4$. The top $k$ trace
dominates the trace on any such plane. Indeed in the eigenbasis the diagonal weights
of a rank-$k$ projection lie in $[0,1]$ and sum to $k$. Hence
\[
              m_k\ge k\sqrt n/(4\sqrt\pi).
\]
For $k>n/2$, symmetry under $\mathsf{Z}\mapsto-\mathsf{Z}$ and $\E\tr \mathsf{Z}=0$ give $m_k=m_{n-k}$. Since
$k(1-k/n)\le\min(k,n-k)$, we obtain $a_{n,k}\ge c_g\sqrt n$ with
$c_g=1/(4\sqrt\pi)$.

\heading{Uniformity over all Gram matrices}
The coordinates of $\mathsf{Z}$ in a Frobenius orthonormal basis of the
symmetric matrices are independent standard normals. Since $\phi_D$
is $1$-Lipschitz for this norm, Gaussian concentration in exponential
moment form \cite[Definition~3.5, Theorem~3.25 and p.~74]{vH} gives
\[
        \E e^{t(\phi_D(\mathsf{Z})-\E\phi_D(\mathsf{Z}))}\le e^{t^2/2}\qquad(t>0).
\]
The function $e^{t\phi_D}$ is convex. Conditional Jensen applied
to \eqref{projection}, positive homogeneity of $\phi_D$ and
\eqref{mean} now give
\[
 \E e^{ta_{n,k}\phi_D(\Pi-\alpha I)}
       \le\E e^{t\phi_D(\mathsf{Z})}
       \le\exp\big(Ct\sqrt{n\delta\log(e/\delta)}+t^2/2\big).
\]
Choose $\delta$ with $C\sqrt{\delta\log(e/\delta)}\le c_g\xi/2$.
Since $a_{n,k}\ge c_g\sqrt n$, Markov's inequality gives
\[
 \mathbb P\{\phi_D(\Pi-\alpha I)>\xi\}
       \le\exp(-tc_g\xi\sqrt n/2+t^2/2).
\]
Taking $t=c_g\xi\sqrt n/2$ gives the bound $e^{-bn}$ with
$b=c_g^2\xi^2/8$.

If a centre $D_0$ of trace at most one is within $r$ of
$E^{\mathsf t}E$ in operator norm, then $E^{\mathsf t}E\le D_0+rI$.
This enlargement costs $mr$ in trace. To keep the trace at most
two, take $r=1/m$ and cover the positive $m$-by-$m$ matrices of
trace at most one by an $r$-net in operator norm with centres in
this set. Disjoint balls of radius $1/(2m)$ around a maximal
separated set fit inside the ball of radius $1+1/(2m)$. There are at most
$(1+2m)^{m(m+1)/2}$ centres. Increase each centre by $I/m$. Its trace is at most two
and it dominates all nearby Gram matrices. Taking a union bound gives the asserted
exceptional probability.
On its complement, applying the bound to $E/\norm E_{\F}$ for
each nonzero $E$ and multiplying back by $\norm E_{\F}^2$ gives
\eqref{sparse}. The zero matrix satisfies it as well.
\end{proof}

\subsection{Restricting rows and columns}\label{ss:restrict}

We next obtain the part of \cite[Lemma~6.3(ii)]{AC} that permits
the sets of coordinates to depend on the matrix. Return to the
hypotheses of Theorem~\ref{th:random} and suppose that the norm
comparison there holds on $V$. We call a subspace $u$-Kashin if
the probability norms on its coordinates satisfy $|x|_1\ge u|x|_2$.

If we retain a fraction $\theta\ge1-\beta$ of the coordinates of
$x$ in a $u$-Kashin space, the deleted terms contribute at most
$\sqrt\beta |x|_2$ to $|x|_1$ by Cauchy--Schwarz. Hence for
$\beta\le u^2/4$ the restriction $x'$ satisfies
\[
       \theta |x'|_1\ge(u-\sqrt\beta)|x|_2\ge(u/2)|x|_2
                             \ge (u/2)\sqrt\theta\,|x'|_2 .
\]
All norms here are probability norms in their own dimensions. Restriction is
injective with inverse norm at most $2/u$ in $L_2$. The image is $(u/2)$-Kashin.

Let $R$ and $J$ be sets of retained row and column indices, respectively, each
retaining a fraction at least $1-\beta_0$, where
$0<\beta_0\le\min(1/10,c^2/4,\kappa^2/4)$. Let $V_R,W_J$ denote the restricted spaces
and $P=P_{W_J^\perp}$. Identify row vectors with their transposes. For $z$ with at
most a fraction $\delta$ of nonzero coordinates,
\[
 (c/2)(|z|_2-|Pz|_2)\le |(I-P)z|_1
              \le\sqrt\delta |z|_2+|Pz|_2 .
\]
For $\sqrt\delta\le c/4$ this gives
$(1+c/2)|Pz|_2\ge(c/4)|z|_2$. Since $c\le1$, we can use
$|Pz|_2\ge(c/8)|z|_2$. Squaring and summing over the rows yields
$\|EP\|_{\F}\ge(c/8)\|E\|_{\F}$.

\heading{A simultaneous estimate}
Fix $\xi=(c/8)^2/6$ in \eqref{sparse}, reducing $\delta$ if needed. For each fixed
$R$, before conditioning on the norm comparison,
$V_R$ has the uniform distribution. Indeed the restriction of a
standard Gaussian matrix to those rows is again standard Gaussian, and $1/3\le
k/|R|\le2/3$. For a matrix $E$ on $R\times J$ with at most a fraction
$\delta$ of nonzero entries in each row and each column, apply
\eqref{sparse} with $\Pi=P_{V_R}$. Subtracting the upper bound for
$\|\Pi EP\|_{\F}^2$ from $\|EP\|_{\F}^2$ and using the estimate
for sparse rows gives
\begin{equation}\label{double}
 \|P_{V_R^\perp}EP\|_{\F}^2\ge(1-k/|R|)\|EP\|_{\F}^2-\xi\|E\|_{\F}^2\ge\xi\|E\|_{\F}^2.
\end{equation}
The probability that the sparse bound fails for one fixed pair
of retained sets is at most $\exp(Cm^2\log(2m)-b|R|)$.
There are at most $2^m e^{nh(\beta_0)}$ pairs, where $h(r)=-r\log r-(1-r)\log(1-r)$.
The row count follows by weighting each deleted set with its Bernoulli probability
at parameter $\beta_0$, at least $e^{-nh(\beta_0)}$. Shrink $\beta_0$ until
$h(\beta_0)<b/4$. The total exceptional bound $\exp(Cm^2\log(2m)+m\log
2+nh(\beta_0)-bn(1-\beta_0))$ tends to zero for fixed $m$. This is simultaneous over
all deletions.

\subsection{Recovering both constraints}
\begin{proof}[Completion of the proof of Theorem~\ref{th:random}]
Intersect the norm comparison event for $V$ with the simultaneous
event in \eqref{double}. Both have probability tending to one. If $X\in\mathcal
C\cap\mathcal D$,
\eqref{minimum} holds trivially. Otherwise subtract a minimizer on
the left of \eqref{minimum}, which leaves the right side unchanged,
and divide by the positive minimum. Denote the resulting matrix by
$X$ again. We have
\[
             p(X)=\min_{Z\in\mathcal C\cap\mathcal D}p(X-Z)=1.
\]
Let $Y$ minimize the $L_1$ distance of each row to $W$ separately. Set $E=X-Y$ and
$\eps=(nm)^{-1}\sum_{a,i}|E_{ai}|$. We must bound $\eps$ away from
zero. If it were very small, we could correct $X$ to a matrix satisfying
both constraints at a cost in $p$ strictly less than one.

We continue to take $\rms A$ over the entries of the actual
matrix $A$, including when we restrict it to a rectangle. Since
zero is an admissible row, $c|Y_{a\cdot}|_{2,m}\le2|X_{a\cdot}|_{1,m}$.
Minkowski gives
\[
      \rms Y\le\frac2c\left(\frac1n\sum_a |X_{a\cdot}|_{1,m}^2\right)^{1/2}
                  \le\frac{2}{cm}\sum_i|X_{\cdot i}|_{2,n}=\frac2c .
\]

\heading{The size of the row error}
Take $0<\beta\le\beta_0$ and $0<\zeta\le1$. If $\eps\le\beta(1-\beta)\delta\zeta$,
delete the rows and columns of $E$ whose original mean absolute entry exceeds
$(1-\beta)\delta\zeta$. Each deleted fraction is at most $\beta$. Denote
restrictions to the retained rectangle $R\times J$ by primes. A
retained row had at most $(1-\beta)m\delta\le |J|\delta$ entries of
modulus greater than $\zeta$. The analogous count in a retained column
is at most $|R|\delta$. Write $E'=E_s+E_b$ with these large entries
in $E_s$, so $\rms{E_b}\le\zeta$. The columns of $X'$ belong to
$V_R$ and the rows of $Y'$ belong to $W_J$. Hence
\[
 P_{V_R^\perp} E_s P_{W_J^\perp}=-P_{V_R^\perp} E_b P_{W_J^\perp}.
\]
By \eqref{double} the Frobenius norm on the left is at least
$\sqrt\xi\,\|E_s\|_{\F}$, whereas the one on the right is at most
$\|E_b\|_{\F}$. Thus $\rms{E'}\le(1+\xi^{-1/2})\zeta$.

\heading{Retained and deleted columns}
We now have the small mean square error that was missing when
we first tried orthogonal projection in \eqref{minimum}. We use
it only on the retained rectangle. The columns of $X'$ belong
to $V_R$, so their linear combinations do too. Hence
$A'=X'P_{W_J}$ has columns in $V_R$, rows in $W_J$, and
$X'-A'=E'P_{W_J^\perp}$. Also $\rms{A'}\le\rms{E'}+(1-\beta)^{-1}\rms Y\le C(c)$.

Let $L_V:V_R\to V$ and $L_W:W_J\to W$ be the inverse restrictions
of Section~\ref{ss:restrict}, extended by zero on the orthogonal
complements. Lift the columns and then the rows by setting
$A=L_V A' L_W^{\mathsf t}$ in ordinary matrix coordinates.
Each term $v w^{\mathsf t}$ with $v\in V_R$ and $w\in W_J$ becomes
$(L_Vv)(L_Ww)^{\mathsf t}$, which restricts to the original term.
Such terms span the matrices satisfying both restricted conditions.
Thus $A\in\mathcal C\cap\mathcal D$ and its restriction is $A'$.
Averaging the squared $L_2$ bounds first over columns and then over
rows gives
\[
 \rms A\le (2/c)\rms{L_V A'}\le 4\rms{A'}/(\kappa c).
\]
The constants are uniform for all allowed $\beta,\zeta$.

On retained columns, inverse restriction in $V$ and Cauchy--Schwarz give
\[
    m^{-1}\sum_{i\in J}|(X-A)_{\cdot i}|_{2,n}
                  \le (2/\kappa)\rms{X'-A'}\le C(c)\zeta .
\]
The preceding estimate is unavailable on the deleted columns.
The Kashin inequality for $X_{\cdot i}$ lets us use their total
$L_1$ error instead. Indeed,
\[
 \frac{\kappa}{m}\sum_{i\notin J}|X_{\cdot i}|_{2,n}
 \le\frac1m\sum_{i\notin J}\big(|E_{\cdot i}|_{1,n}+|Y_{\cdot i}|_{1,n}\big)
 \le\eps+\sqrt\beta\,\rms Y .
\]
The last step uses Cauchy--Schwarz on at most $\beta m$ columns.
The contribution from $A$ is likewise at most $\sqrt\beta\,\rms A$.
Thus $1\le p(X-A)$ gives
\[
        1\le C(c)(\zeta+\sqrt\beta+\eps).
\]
Choose $\beta,\zeta$ so that each of the first two terms including $C(c)$ is at most
$1/4$. If $\eps\le\min(\beta(1-\beta)\delta\zeta,1/(4C(c)))$, this is impossible.
The reciprocal of this last positive threshold suffices in \eqref{minimum}. By
duality this proves the extension estimate simultaneously for all maps.
\end{proof}

\needspace{36\baselineskip}
\section*{AI Declaration}
My starting point was the proof of sufficiency in my companion manuscript,
\emph{Mixing perturbations on subspaces of Banach space sums}.
There I established a positive answer to M\"uller's question for spaces
isomorphic to closed subspaces of countable $\ell^p$-sums
($1 \le p < \infty$) or $c_0$-sums of finite-dimensional spaces.
In fact, arbitrarily small compact perturbations suffice to obtain
mixing operators in that setting.

I wanted to understand whether the geometric hypothesis could be removed.
Examining the earlier proof revealed where the difficulty lay.
Uniformly bounded coefficient functionals suffice to correct a summable
family of errors on approximate eigenvectors. The subsequent spectral
correction, however, uses a bounded projection onto a copy of $\ell^p$
or $c_0$. The space constructed in the present paper admits no such
projection. Failure of the earlier method alone could not settle the
question, since even the identity on this space is a norm limit of
mixing operators.

I returned to the case $I+Q$ with $Q$ quasinilpotent, which also
occurs in a question raised by James Boland in 2014. Two developments
concerning invariant subspaces and invariant subsets in December 2026
helped clarify the difficulty. Badea's quasinilpotents without
nontrivial closed invariant subspaces are norm limits of nilpotents.
Their translates by the identity therefore admit mixing approximants
by Boland's theorem. The operators constructed by Badea, Calderaro,
Noor and Viana Reis have dense orbits from every nonzero vector,
but their spectra contain zero. These particular operators cannot
approximate an invertible $I+Q$.

M\"uller's question concerns the approximation of each prescribed
operator satisfying three spectral conditions on its own Banach space.
To disprove sufficiency, I needed to construct one such operator
together with an entire norm neighbourhood containing no hypercyclic
operator.

From this point onwards, in this particular paper, conversation with Astra proved exceptionally valuable in pushing the work towards the conclusion. The constructions of Aznay and Chabbabi and of Acuaviva suggested a way forward. Placing Acuaviva's repeated graphs in the kernel of a prescribed quotient allowed me to retain two complementary operator estimates on the same space. Reversing the factors then reduced the problem to a Hilbert space estimate independent of the length of the orbit. The proof of the main theorem is independent of the companion manuscript.

\end{document}